\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,backgrounds}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={Hidden free fermions from supercharges on bipartite permutation graphs},pdfauthor={Kohei Fukai}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\allowdisplaybreaks

\newtheorem{thm}{Theorem}

\newtheorem{prop}{Proposition}

\newtheorem{lem}{Lemma}

\newtheorem{cor}{Corollary}

\theoremstyle{definition}
\newtheorem{define}{Definition}

\numberwithin{equation}{section}
\crefname{thm}{Theorem}{Theorems}
\crefname{prop}{Proposition}{Propositions}
\crefname{lem}{Lemma}{Lemmas}
\crefname{cor}{Corollary}{Corollaries}
\crefname{define}{Definition}{Definitions}
\crefname{figure}{Figure}{Figures}
\crefname{appendix}{Appendix}{Appendices}

\tikzset{
  vA/.style={circle,draw=CadetBlue,fill=white,inner sep=0pt,minimum size=2.9mm,line width=1.1pt},
  vB/.style={circle,draw=CadetBlue,fill=Gray!45,inner sep=0pt,minimum size=2.9mm,line width=1.1pt},
  vHi/.style={draw=RoyalBlue!90!black,fill=RoyalBlue,line width=1.1pt},
  vHiRing/.style={draw=RoyalBlue,line width=1.35pt,preaction={draw=RoyalBlue!25,line width=3.2pt}},
  eNode/.style={rectangle,rounded corners=1.2pt,draw=CadetBlue,fill=white,inner sep=0pt,minimum size=3.1mm,line width=1.1pt},
  eBlue/.style={eNode,draw=RoyalBlue!90!black,fill=RoyalBlue},
  eRed/.style={eNode,draw=BrickRed!90!black,fill=BrickRed},
  vLbl/.style={font=\footnotesize,inner sep=1.2pt,text=black!90},
  eLbl/.style={font=\footnotesize,inner sep=1.6pt},
  edgeN/.style={draw=Gray!85,line width=0.85pt},
  edgeK/.style={draw=RoyalBlue,line width=1.75pt},
  edgeM/.style={draw=BrickRed,line width=1.75pt},
  edgeAdd/.style={draw=BrickRed!90!black,densely dashed,line width=1.1pt},
  edgeForb/.style={draw=BrickRed!85!black,densely dashed,line width=1.35pt},
  edgeDark/.style={draw=black!80,line width=1.1pt},
  edgeComp/.style={draw=RoyalBlue!90!black,line width=1.7pt},
  mapArrow/.style={-{Stealth[length=4.5pt,width=3.5pt]},semithick,draw=Gray!90!black}
}

\title{Hidden free fermions from supercharges\\on bipartite permutation graphs}
\author{Kohei Fukai\thanks{RIKEN iTHEMS, Wako, Saitama 351-0198, Japan; \texttt{kohei.fukai@riken.jp}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We construct a family of integrable spin chains with hidden free-fermion spectra by squaring a Hermitian supercharge.
The key to the solution is a graph that encodes which terms in the supercharge commute.
We obtain an exact solution whenever this graph is a connected bipartite permutation graph, even when the frustration graph of the Hamiltonian contains claws.
The induced matchings of the former graph give rise to a family of commuting transfer matrices and determine the single-particle energies.
For generic couplings, we explicitly construct the fermionic raising and lowering operators.
Our construction encompasses the open free-fermions-in-disguise and square-ladder chains and yields new models with multi-spin interactions of arbitrary range.
\end{abstract}

\section{Introduction}
\label{sec:introduction}

Systems that map to free fermions are among the most tractable quantum many-body models.
The Jordan--Wigner transformation~\cite{jordan-wigner} maps certain spin Hamiltonians to fermion bilinears and solves them exactly~\cite{XX-original,Schulz-Mattis-Lieb}.
The frustration graph $G$ records which Pauli terms anticommute.
These terms admit an injective assignment to Majorana bilinears precisely when $G$ is a line graph~\cite{chapman-jw} (see also Refs.~\cite{japan-free-fermion-JW,chapman-subsystem-codes}).

A free-fermion spectrum also arises without such a representation.
In the open free-fermions-in-disguise (FFD) chain~\cite{fendley-fermions-in-disguise}, raising and lowering operators are constructed from a transfer matrix and an edge operator for arbitrary couplings.
This construction extends to models whose frustration graphs are (even-hole, claw)-free~\cite{fermions-behind-the-disguise}.
Every nonempty such graph has a simplicial clique~\cite{evenhole-simplicial}.
More generally, if $G$ is connected and claw-free and has a simplicial clique, the Hamiltonian admits a free-fermion solution in each even-hole symmetry sector~\cite{unified-graph-th}.
These criteria can also be applied after collapsing twin vertices~\cite{ruh-elman-twin-collapse}.

Extensions to multi-spin interactions~\cite{alcaraz-medium-fermion-1,alcaraz-medium-fermion-2,alcaraz-nonhomogeneous-multispin} and parafermions~\cite{free-parafermionic-graphs} have also been studied.
Work on the FFD chain and its generalizations has addressed the Hilbert-space structure and eigenstates~\cite{eric-lorenzo-ffd-1,sajat-solving-ffd-1}, real-time correlation functions~\cite{sajat-ffd-corr,fukai2026paths,szasz-ffd-quench}, quantum circuits~\cite{sajat-floquet,eric-lorenzo-circuits,pozsgay-ffd-complexity}, and dissipative dynamics~\cite{sajat-dissipative-ffd}.

Correlated couplings can produce a free-fermion spectrum even when the frustration graph contains claws.
In the chain of Ref.~\cite{sajat-FP-model}, the Hamiltonian is the anticommutator of two Hermitian supercharges built from anticommuting operators, and relations among its terms and couplings yield a commuting family of transfer matrices.
It interpolates between the open FFD chain and an integrable supersymmetric chain~\cite{gyuri-susy-1} that is unitarily equivalent~\cite{gyuri-susy-2} to the Cooper-pair chain~\cite{cooper-anyon}, an earlier model with a free-fermion spectrum under open boundary conditions.
More broadly, Hamiltonians constructed from supercharges originate in lattice supersymmetry and supersymmetric quantum mechanics~\cite{nicolai-1976,witten-1982,fendley-schoutens-deboer}, including interacting Majorana chains defined as squares of Hermitian supercharges~\cite{sannomiya-katsura}.
Further examples with claws arise from constraints on the couplings~\cite{sajat-claws,pozsgay-ffd-without-degeneracies} and from adding Krylov currents to the FFD chain~\cite{ruh2026krylov}.
For which bipartite graphs does the supercharge construction of Ref.~\cite{sajat-FP-model} yield an exact free-fermion model?

Let $\Lambda=(A\sqcup B,E)$ be a finite simple bipartite graph, and place a Hermitian involution $q_v$ and a real coupling $c_v$ at each vertex $v\in A\sqcup B$.
Operators within $A$ pairwise anticommute, operators within $B$ pairwise anticommute, and operators $q_a,q_b$ across the bipartition commute when $ab\in E$ and anticommute when $ab\notin E$.
The two Hermitian supercharges $Q_A=\sum_{a\in A}c_aq_a$ and $Q_B=\sum_{b\in B}c_bq_b$ each square to a scalar, and their anticommutator is the edge Hamiltonian
\begin{equation}
  H=\frac12\{Q_A,Q_B\}=\sum_{ab\in E}c_ac_b\,q_aq_b .
  \label{eq:intro-H}
\end{equation}
Equivalently, setting $Q=Q_A+Q_B$ gives $H=\frac12(Q^2-\sum_{v\in A\sqcup B}c_v^2)$.

In the open FFD chain~\cite{fendley-fermions-in-disguise}, the generators $h_2,\dots,h_L$ anticommute precisely at separations one and two, so the frustration graph is the square of a path, $G=P_{L-1}^2$.
Writing $h_j=q_{j-1}q_j$ identifies each vertex of $G$ with an edge of the supercharge graph, which is simply the path $\Lambda=P_L$.
Square ladders give the chain of Ref.~\cite{sajat-FP-model}, and wider or modulated bands give new multi-spin chains (\cref{sec:chains}).

All of these supercharge graphs are bipartite permutation graphs~\cite{spinrad-brandstadt-stewart}, equivalently proper interval bigraphs or bipartite asteroidal-triple-free graphs~\cite{hell-huang}.
A bipartite graph belongs to this class precisely when its parts admit linear orderings $a_1<\dots<a_p$ and $b_1<\dots<b_q$, called a strong ordering, such that whenever two edges cross they complete a 4-cycle~\cite{spinrad-brandstadt-stewart}.
In a connected graph, each vertex is then joined to a consecutive interval of the opposite part whose endpoints advance monotonically, giving an inherently one-dimensional structure that accommodates arbitrary interaction range and spatial modulation.
In \cref{fig:landscape}, the FFD chain lies in the overlap of this family with the (even-hole, claw)-free class.
Square ladders with at least three rungs give frustration graphs with claws.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  title/.style={font=\small\bfseries,align=center},
  family/.style={font=\footnotesize\bfseries,align=center},
  example/.style={font=\footnotesize,align=center},
  detail/.style={font=\scriptsize,align=center},
  bond/.style={draw=RoyalBlue!80!black,line width=0.85pt},
  siteA/.style={circle,draw=RoyalBlue!85!black,fill=white,line width=0.8pt,inner sep=0pt,minimum size=3.4pt},
  siteB/.style={circle,draw=RoyalBlue!85!black,fill=RoyalBlue!22,line width=0.8pt,inner sep=0pt,minimum size=3.4pt}]
  \def\classoval{(0,1)
    .. controls (0.83,1) and (1,0.83) .. (1,0)
    .. controls (1,-0.83) and (0.83,-1) .. (0,-1)
    .. controls (-0.83,-1) and (-1,-0.83) .. (-1,0)
    .. controls (-1,0.83) and (-0.83,1) .. cycle}

  \draw[rounded corners=11pt,draw=black!60,line width=0.85pt]
    (0,0) rectangle (15.70,9.15);
  \node[title] at (7.85,8.75) {Free-fermion models};
  \draw[rounded corners=9pt,draw=CadetBlue!80!black,fill=CadetBlue!4,line width=0.9pt]
    (0.22,0.23) rectangle (9.42,8.34);
  \draw[rounded corners=9pt,draw=BrickRed!85!black,fill=BrickRed!4,line width=1.1pt]
    (9.62,0.23) rectangle (15.48,8.34);
  \node[title,text=CadetBlue!62!black] at (4.82,7.93)
    {Simplicial claw-free models~\cite{unified-graph-th}};
  \node[detail] at (4.82,7.53) {Independent couplings, free in each even-hole sector};
  \node[title,text=BrickRed!85!black] at (12.55,7.93) {Models with claws};

  \fill[rounded corners=8pt,RoyalBlue,opacity=0.10] (0.44,0.46) rectangle (15.26,4.78);
  \begin{scope}[shift={(3.35,4.41)},x=2.82cm,y=2.84cm]
    \draw[draw=Gray!85!black,fill=Gray!14,fill opacity=0.48,line width=0.85pt] \classoval;
  \end{scope}
  \begin{scope}[shift={(6.11,4.41)},x=3.02cm,y=2.84cm]
    \draw[draw=BrickRed!85!black,fill=BrickRed!12,fill opacity=0.47,line width=1pt] \classoval;
  \end{scope}
  \begin{scope}[shift={(3.35,4.41)},x=2.82cm,y=2.84cm]
    \draw[draw=Gray!85!black,line width=0.85pt] \classoval;
  \end{scope}
  \begin{scope}
    \clip[rounded corners=8pt] (0.44,0.46) rectangle (15.26,4.78);
    \fill[RoyalBlue!62!black] (0.44,0.46) rectangle (15.26,1.29);
  \end{scope}
  \draw[rounded corners=8pt,draw=RoyalBlue!72!black,line width=1.5pt]
    (0.44,0.46) rectangle (15.26,4.78);
  \node[text=white] at (7.85,0.88)
    {{\large\bfseries This work}\enspace\textbar\enspace
      {\small Bipartite permutation supercharge graphs $\Lambda$}};

  \node[detail,font=\scriptsize\bfseries] at (2.22,6.55)
    {Line graphs\\\cite{chapman-jw,japan-free-fermion-JW}};
  \node[detail,font=\scriptsize\bfseries,text=BrickRed!85!black] at (7.28,6.42)
    {(Even-hole,\\claw)-free~\cite{fermions-behind-the-disguise}};
  \node[example] at (1.95,5.55) {Kitaev\\ honeycomb\\ model~\cite{kitaev-honeycomb}};
  \node[example] at (4.72,5.50) {Open chains\\ XY and TFI};
  \node[detail] at (7.46,5.50)
    {Alcaraz--Pimenta\\ chains~\cite{alcaraz-medium-fermion-1,alcaraz-medium-fermion-2}};

  \node[family] at (2.02,3.69) {$K_{2,n}$, $n\ge2$};
  \node[detail] at (2.02,3.25) {$G\cong L(K_{2,n})$};
  \node[family] at (4.72,3.69) {Star $K_{1,n}$};
  \node[detail] at (4.72,3.25) {$G\cong K_n$};

  \begin{scope}[shift={(6.74,4.27)}]
    \draw[bond] (0,0) -- (1.68,0);
    \foreach \idx/\x in {0/0,1/0.28,2/0.56,3/0.84,4/1.12,5/1.40,6/1.68} {
      \ifodd\idx \node[siteB] at (\x,0) {}; \else \node[siteA] at (\x,0) {}; \fi
    }
  \end{scope}
  \node[family] at (7.58,3.69) {Fendley model};
  \node[detail] at (7.58,3.25) {FFD chain~\cite{fendley-fermions-in-disguise}};
  \node[detail] at (7.58,2.80) {$\Lambda=P_L$, $G=P_{L-1}^2$};

  \begin{scope}[shift={(12.55,6.65)}]
    \foreach \angle in {0,120,240}
      \draw[BrickRed!85!black,line width=0.9pt] (0,0) -- (\angle:0.43)
        node[circle,fill=BrickRed!85!black,inner sep=1.45pt] {};
    \fill[BrickRed!85!black] (0,0) circle[radius=1.6pt];
  \end{scope}
  \node[example] at (12.55,5.54)
    {Other solvable models~\cite{sajat-claws,pozsgay-ffd-without-degeneracies,ruh2026krylov}};

  \foreach \k/\level in {1/4.27,2/2.64} {
    \begin{scope}[shift={(11.35,\level)},x=0.60cm,y=0.60cm]
      \foreach \y in {-0.5,0.5} \draw[bond] (0,\y) -- (4,\y);
      \foreach \i in {0,...,4} \draw[bond] (\i,-0.5) -- (\i,0.5);
      \ifnum\k=2
        \foreach \i in {0,1,2} {
          \draw[bond] (\i,-0.5) -- ({\i+2},0.5);
          \draw[bond] (\i,0.5) -- ({\i+2},-0.5);
        }
      \fi
      \foreach \i in {0,...,4} {
        \ifodd\i
          \node[siteB] at (\i,0.5) {};
          \node[siteA] at (\i,-0.5) {};
        \else
          \node[siteA] at (\i,0.5) {};
          \node[siteB] at (\i,-0.5) {};
        \fi
      }
    \end{scope}
  }
  \node[family] at (12.55,3.69) {Fendley--Pozsgay model~\cite{sajat-FP-model}};
  \node[detail] at (12.55,3.30) {Square ladder with $L\ge3$ rungs};
  \node[family] at (12.55,2.02) {Five-site spin chain};
  \node[detail] at (12.55,1.62) {$a_i\sim b_j$ for $|i-j|\le2$ (\cref{sec:five-site})};
\end{tikzpicture}
\caption{Schematic overview of this work in relation to earlier graph-theoretic free-fermion frameworks.
The left box classifies models with independent couplings by their frustration graph $G$, whereas the right box shows models whose frustration graphs contain claws (illustrated by the red $K_{1,3}$).
The blue region marks the bipartite permutation supercharge models treated here, with representative supercharge graphs $\Lambda$ drawn in blue (open and shaded circles mark the two parts of the bipartition).
Chain examples are placed according to their frustration graphs at sufficiently large length (TFI denotes the transverse-field Ising chain).
See \cref{fig:fendley-graphs} for the correspondence between $\Lambda$ and $G$ on the FFD chain, \cref{sec:chains} for explicit spin-chain realizations, and \cref{sec:outlook} for supercharge graphs outside the bipartite permutation class.}
\label{fig:landscape}
\end{figure}

In this paper, we derive a free-fermion spectrum for connected bipartite permutation graphs from the crossing property of a strong ordering.
We construct the conserved charges by summing products of Hamiltonian terms over \emph{induced matchings} of $\Lambda$.
These are sets of disjoint edges with no edge joining two of them, as in \cref{fig:ladder-pairs}(a) and~(b).
These charges commute with both supercharges and with one another (\cref{thm:commuting,cor:commuting,thm:mutual}).
We then ask at which vertices $v$ the operator $\chi_v$ that flips the sign of $q_v$ alone satisfies the boundary identity.
Two forbidden configurations answer this question on any bipartite graph (\cref{prop:boundary}).
In a strong ordering we can always take the first vertex of either part, and the deletion recursion at these vertices gives a scalar inversion relation (\cref{thm:inversion}).
For generic couplings, the Krylov generating function of the edge operator~\cite{fukai2026paths} gives the free-fermion modes, the factorized transfer matrix and Hamiltonian, and the real-time edge autocorrelation (\cref{thm:Phi-transfer,thm:Phi-anticomm,cor:modes,thm:factorization,prop:edge-expansion,cor:edge-autocorrelation}).
In finite-dimensional representations containing the edge operator, the spectral formula extends by continuity to all real vertex couplings (\cref{cor:spectrum}).
For general bipartite graphs, we also show that mutual commutativity of these charges holds for all vertex couplings if and only if $\Lambda$ contains no induced subdivided claw (\cref{prop:bipartite-iff}).
No external graph-theoretic structure theorems are required anywhere in the derivation.

The paper is organized as follows.
\Cref{sec:model} defines the bipartite supercharge algebra, the transfer matrix, the induced matching polynomial, and strong orderings.
\Cref{sec:charges} proves charge commutativity on bipartite permutation graphs and establishes the subdivided-claw criterion for general bipartite graphs.
\Cref{sec:inversion} characterizes the edge operators and states the deletion recursion and inversion relation, with proofs in \cref{app:inversion}.
\Cref{sec:spectrum} constructs the Krylov generating function, free-fermion modes, spectrum, and edge-operator autocorrelation.
\Cref{sec:chains} presents explicit spin-chain realizations, including the FFD chain, the square-ladder chain, arbitrary-range $(2k+1)$-site chains, and a general local realization for spatially modulated bipartite permutation graphs.
\Cref{sec:outlook} discusses extensions beyond bipartite permutation graphs and open questions.

\section{Bipartite supercharges and strong orderings}
\label{sec:model}

Let $\Lambda=(A\sqcup B,E)$ be a finite simple bipartite graph, called the \emph{supercharge graph}, with parts $A$ and $B$.
At each vertex $v\in A\sqcup B$ we place a Hermitian involution $q_v$ ($q_v^\dagger=q_v$, $q_v^2=1$) obeying
\begin{equation}
  \{q_a,q_{a'}\}=2\delta_{aa'},
  \qquad
  \{q_b,q_{b'}\}=2\delta_{bb'},
  \qquad
  q_aq_b=
  \begin{cases}
    \phantom{-}q_bq_a & \text{if }ab\in E,\\
    -q_bq_a & \text{if }ab\notin E,
  \end{cases}
  \label{eq:q-algebra}
\end{equation}
for all $a,a'\in A$ and $b,b'\in B$.
These operators generate the graph-Clifford algebra of the complement of $\Lambda$ in the convention that adjacent generators anticommute~\cite{graph-clifford,sajat-solving-ffd-1}.\footnote{For any ordering $v_1,\dots,v_n$ of $A\sqcup B$, the operators $q_i=X_i\prod_{j<i,\,v_jv_i\notin E}Z_j$ realize \eqref{eq:q-algebra} on $n$ spins~\cite{sajat-solving-ffd-1}.
For a local realization on bounded-bandwidth chains, see \cref{sec:modulated}.}
With real vertex couplings $c_v$, the two Hermitian supercharges
\begin{equation}
  Q_A=\sum_{a\in A}c_aq_a,
  \qquad
  Q_B=\sum_{b\in B}c_bq_b
  \label{eq:supercharges}
\end{equation}
each square to a scalar, $Q_A^2=\sum_{a\in A}c_a^2$ and $Q_B^2=\sum_{b\in B}c_b^2$, because operators within each part pairwise anticommute.
Their anticommutator cancels all non-edges and yields the edge Hamiltonian
\begin{equation}
  H=\frac12\{Q_A,Q_B\}=\sum_{e\in E}b_eh_e,
  \qquad
  h_{ab}=q_aq_b,
  \qquad
  b_{ab}=c_ac_b .
  \label{eq:hamiltonian}
\end{equation}
Setting $Q=Q_A+Q_B$ gives the equivalent single-supercharge form $H=\frac12(Q^2-\sum_{v}c_v^2)$.
On a path, \eqref{eq:hamiltonian} reproduces the open FFD chain in the supercharge form of Eq.~(4.6) of Ref.~\cite{fendley-fermions-in-disguise}; on the square ladder, $Q_A$ and $Q_B$ correspond to the two supercharge pieces of Ref.~\cite{sajat-FP-model}, and \eqref{eq:hamiltonian} reproduces Eq.~(2.12) there (\cref{sec:chains}).

Each edge generator $h_{ab}=q_aq_b$ is a Hermitian involution ($h_{ab}^\dagger=h_{ab}$, $h_{ab}^2=1$).
From \eqref{eq:q-algebra}, two edge generators $h_e$ and $h_f$ anticommute precisely when $e$ and $f$ share a vertex or are disjoint and joined by exactly one edge of $\Lambda$; otherwise they commute.
In particular, disjoint edges $ab$ and $a'b'$ commute in two distinct cases: when no edge joins them, and when both $ab'$ and $a'b$ lie in $E$ so that $a\,b\,a'\,b'$ is an induced 4-cycle.
On every induced 4-cycle, \eqref{eq:q-algebra} and the factorization $b_{xy}=c_xc_y$ give, respectively,
\begin{equation}
  h_{ab}h_{a'b'}=-h_{ab'}h_{a'b},
  \qquad
  b_{ab}b_{a'b'}=b_{ab'}b_{a'b} .
  \label{eq:four-cycle}
\end{equation}
For the square ladder, \eqref{eq:four-cycle} is relation~(2.17) of Ref.~\cite{sajat-FP-model}.
Consequently, the two opposite edge pairs of every 4-cycle cancel in $H^2$, leaving $H^2=\sum_{e\in E}b_e^2+2\mathcal{Q}^{(2)}$, where $\mathcal{Q}^{(2)}$ sums over two-edge induced matchings.

\begin{define}[Induced-matching charges and transfer matrix]
\label{define:charges}
Let $\mathcal{M}_k(\Lambda)$ denote the set of \emph{induced matchings} of size $k$, that is, sets of $k$ disjoint edges whose endpoints span no other edges of $\Lambda$.
We define the $k$th \emph{induced-matching charge} ($k\ge0$) and the \emph{transfer matrix} by
\begin{equation}
  \mathcal{Q}^{(k)}=\sum_{M\in\mathcal{M}_k(\Lambda)}\prod_{e\in M}(b_eh_e),
  \qquad
  T(u)=\sum_{k\ge0}(-u)^k\mathcal{Q}^{(k)},
  \label{eq:charges}
\end{equation}
where the factors in each product commute because $M$ is an induced matching.
\end{define}

Here $\mathcal{Q}^{(0)}=1$ from the empty matching and $\mathcal{Q}^{(1)}=H$.
Of the five pairs shown in \cref{fig:ladder-pairs}, only (a) and~(b) are induced matchings and hence contribute to $\mathcal{Q}^{(2)}$.
The generators in (e) also commute.
Their contribution to $H^2$ cancels by \eqref{eq:four-cycle}.

\begin{define}[Induced matching polynomial]
\label{define:matching-poly}
The \emph{induced matching polynomial} of $\Lambda$ is
\begin{equation}
  P_\Lambda(x)=\sum_{k\ge0}(-x)^k\sum_{M\in\mathcal{M}_k(\Lambda)}\prod_{e\in M}b_e^2 ,
  \label{eq:matching-poly}
\end{equation}
where the $k=0$ empty matching contributes $1$.
\end{define}

Let $d$ be the largest size of an induced matching of $\Lambda$, so that $\deg P_\Lambda=d$ whenever all vertex couplings are nonzero.
We write $T_\Lambda(u)$ when the graph needs to be specified.
The vertex couplings $c_v$ vary independently, and setting $c_v=0$ on a vertex set $W\subseteq A\sqcup B$ restricts $Q_A,Q_B,H,T_\Lambda,$ and $P_\Lambda$ to the induced subgraph $\Lambda-W$.

\begin{samepage}
Each vertex of the frustration graph $G$ represents a Hamiltonian term $b_eh_e$, with two vertices adjacent when their generators anticommute~\cite{chapman-jw,fermions-behind-the-disguise}.
The square of the line graph, $L(\Lambda)^2$, has the edges of $\Lambda$ as its vertices, with two edges adjacent if they share a vertex or are joined by an edge; its independent sets are precisely the induced matchings of $\Lambda$.
On any bipartite graph, adding edges between opposite sides of every induced 4-cycle turns $G$ into $L(\Lambda)^2$ (dashed lines in \cref{fig:three-graphs}).
The charges in \eqref{eq:charges} use independent sets of $L(\Lambda)^2$ as on the square ladder~\cite{sajat-FP-model}, whereas those of Ref.~\cite{fermions-behind-the-disguise} use independent sets of $G$.

\end{samepage}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  map text/.style={font=\scriptsize,align=center,text=black!75}]
  \begin{scope}
    \node[vA,label={[vLbl]above left:$a_1$}]  (q1) at (-0.88,0.72) {};
    \node[vB,label={[vLbl]above right:$b_1$}] (q2) at ( 0.88,0.72) {};
    \node[vA,label={[vLbl]below right:$a_2$}] (q3) at ( 0.88,-0.72) {};
    \node[vB,label={[vLbl]below left:$b_2$}]  (q4) at (-0.88,-0.72) {};
    \begin{scope}[on background layer]
      \draw[edgeK] (q1) -- node[above=2pt,eLbl,RoyalBlue!90!black] {$e_1$} (q2);
      \draw[edgeN] (q2) -- node[right=2pt,eLbl] {$e_2$} (q3);
      \draw[edgeK] (q4) -- node[below=2pt,eLbl,RoyalBlue!90!black] {$e_3$} (q3);
      \draw[edgeN] (q1) -- node[left=2pt,eLbl] {$e_4$} (q4);
    \end{scope}
    \node at (0,-1.65) {Supercharge graph $\Lambda$};
  \end{scope}
  \foreach \panel/\offset in {G/5.15,B/10.30} {
    \begin{scope}[xshift=\offset cm]
      \node[eBlue,label={[vLbl,RoyalBlue!90!black]above:$e_1$}] (\panel-a) at (0,0.88) {};
      \node[eNode,label={[vLbl]right:$e_2$}]                     (\panel-b) at (1.06,0) {};
      \node[eBlue,label={[vLbl,RoyalBlue!90!black]below:$e_3$}] (\panel-c) at (0,-0.88) {};
      \node[eNode,label={[vLbl]left:$e_4$}]                      (\panel-d) at (-1.06,0) {};
      \begin{scope}[on background layer]
        \draw[edgeN] (\panel-a)--(\panel-b)--(\panel-c)--(\panel-d)--(\panel-a);
      \end{scope}
    \end{scope}
  }
  \begin{scope}[on background layer]
    \draw[edgeAdd] (B-a)--(B-c);
    \draw[edgeAdd,preaction={draw=white,line width=3pt,solid}] (B-d)--(B-b);
  \end{scope}
  \draw[mapArrow] (1.78,0) -- node[above=2pt,map text] {edges to\\vertices} (3.32,0);
  \draw[mapArrow] (6.93,0) -- node[above=2pt,map text] {link opposite\\sides} (8.47,0);
  \node at (5.15,-1.65) {Frustration graph $G$};
  \node at (10.30,-1.65) {Square of line graph $L(\Lambda)^2$};
  \node[map text] at (0,-2.08) {edges label terms in $H$};
  \node[map text] at (5.15,-2.08) {links mark anticommutation};
  \node[map text] at (10.30,-2.08) {independent sets $=$ induced matchings of $\Lambda$};
\end{tikzpicture}
\caption{The same 4-cycle viewed in the three graphs (white vertices in $A$, gray vertices in $B$).
The opposite edges $e_1=a_1b_1$ and $e_3=a_2b_2$ (blue) give commuting terms $h_{e_1}$ and $h_{e_3}$, so $\{e_1,e_3\}$ is independent in $G$.
The dashed links in $L(\Lambda)^2$ exclude both opposite pairs, $\{e_1,e_3\}$ and $\{e_2,e_4\}$, whose contributions cancel by \eqref{eq:four-cycle}.
Thus no two edges of this square form an induced matching and $\mathcal{Q}^{(2)}=0$.}
\label{fig:three-graphs}
\end{figure}

\begin{figure}[tbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  edgeJ/.style={draw=black!85,line width=1.8pt},
  vJ/.style={draw=black!85,fill=black!85,line width=1.1pt},
  lbl/.style={font=\footnotesize,inner sep=1.8pt},
  note/.style={font=\scriptsize,text=black!75},
  ladder/.pic={
    \node[vA,label={[vLbl]above:$u_1$}] (-u1) at (0.0,1.08) {};
    \node[vB,label={[vLbl]above:$u_2$}] (-u2) at (1.1,1.08) {};
    \node[vA,label={[vLbl]above:$u_3$}] (-u3) at (2.2,1.08) {};
    \node[vB,label={[vLbl]above:$u_4$}] (-u4) at (3.3,1.08) {};
    \node[vB,label={[vLbl]below:$v_1$}] (-v1) at (0.0,0.0) {};
    \node[vA,label={[vLbl]below:$v_2$}] (-v2) at (1.1,0.0) {};
    \node[vB,label={[vLbl]below:$v_3$}] (-v3) at (2.2,0.0) {};
    \node[vA,label={[vLbl]below:$v_4$}] (-v4) at (3.3,0.0) {};
    \begin{scope}[on background layer]
      \draw[edgeN] (-u1)--(-u2)--(-u3)--(-u4) (-v1)--(-v2)--(-v3)--(-v4);
      \draw[edgeN] (-u1)--(-v1) (-u2)--(-v2) (-u3)--(-v3) (-u4)--(-v4);
    \end{scope}
  }]
  \pic (a) at (2.65,3.15) {ladder};
  \begin{scope}[on background layer]
    \draw[edgeK] (a-u1) -- node[left,lbl,RoyalBlue!90!black] {$e$} (a-v1);
    \draw[edgeK] (a-u3) -- node[right,lbl,RoyalBlue!90!black] {$f$} (a-v3);
  \end{scope}
  \node at (4.30,2.34) {(a) Next-nearest rungs};
  \node[note] at (4.30,1.93) {$\{e,f\}\in\mathcal{M}_2(\Lambda)$, $[h_e,h_f]=0$};

  \pic (b) at (7.95,3.15) {ladder};
  \begin{scope}[on background layer]
    \draw[edgeK] (b-u1) -- node[left,lbl,RoyalBlue!90!black] {$e$} (b-v1);
    \draw[edgeK] (b-u3) -- node[below,lbl,RoyalBlue!90!black] {$f$} (b-u4);
  \end{scope}
  \node at (9.60,2.34) {(b) Rung and far rail edge};
  \node[note] at (9.60,1.93) {$\{e,f\}\in\mathcal{M}_2(\Lambda)$, $[h_e,h_f]=0$};

  \pic (c) at (0,0) {ladder};
  \begin{scope}[on background layer]
    \draw[edgeM] (c-u1) -- node[left,lbl,BrickRed] {$e$} (c-v1);
    \draw[edgeM] (c-u1) -- node[below,lbl,BrickRed] {$f$} (c-u2);
  \end{scope}
  \node[vA,vJ] at (c-u1) {};
  \node at (1.65,-0.81) {(c) Shared endpoint};
  \node[note] at (1.65,-1.22) {$\{h_e,h_f\}=0$};

  \pic (d) at (5.3,0) {ladder};
  \begin{scope}[on background layer]
    \draw[edgeJ] (d-u1) -- (d-u2);
    \draw[edgeM] (d-u1) -- node[left,lbl,BrickRed] {$e$} (d-v1);
    \draw[edgeM] (d-u2) -- node[below,lbl,BrickRed] {$f$} (d-u3);
  \end{scope}
  \node at (6.95,-0.81) {(d) One joining edge};
  \node[note] at (6.95,-1.22) {$\{h_e,h_f\}=0$};

  \pic (e) at (10.6,0) {ladder};
  \begin{scope}[on background layer]
    \draw[edgeJ] (e-u1) -- (e-u2) (e-v1) -- (e-v2);
    \draw[edgeM] (e-u1) -- node[left,lbl,BrickRed] {$e$} (e-v1);
    \draw[edgeM] (e-u2) -- node[right,lbl,BrickRed] {$f$} (e-v2);
  \end{scope}
  \node at (12.25,-0.81) {(e) Opposite sides of a square};
  \node[note] at (12.25,-1.22) {$[h_e,h_f]=0$, linked in $L(\Lambda)^2$};
\end{tikzpicture}
\caption{Induced matchings on the four-rung square ladder.
The vertices $u_j$ and $v_j$ lie on the upper and lower rails of rung $j$, respectively.
White and gray mark the parts $A$ and $B$.
In (a) and (b), the blue edges $e=u_1v_1$ and $f$ form an induced matching because they are disjoint and no edge joins them.
In (c), the red edges share the black vertex.
In (d) and (e), the red edges form a matching.
The black edges joining them, one in (d) and two in (e), prevent these matchings from being induced.
The generators anticommute in (c) and (d).
In (e) they commute, so only $L(\Lambda)^2$ links the two edges.}
\label{fig:ladder-pairs}
\end{figure}

\medskip
\noindent\begin{minipage}{\linewidth}
Place $A$ above $B$, order each row from left to right, and draw the edges as straight segments.
The proofs in \cref{sec:charges} and \cref{app:inversion} use a single rule for crossings.

\newcommand{\crossingDiagram}[1]{%
  \begin{tikzpicture}[baseline=-0.55ex]
    \foreach \x/\i/\j in {0/i/j,1.40/{i'}/{j'}} {
      \node[vA,label={[vLbl]above:$a_{\i}$}] (a\i) at (\x,0.52) {};
      \node[vB,label={[vLbl]below:$b_{\j}$}] (b\j) at (\x,-0.52) {};
    }
    \draw[edgeDark] (ai)--(bj') (ai')--(bj);
    #1
  \end{tikzpicture}%
}
\begin{define}[Strong ordering]
\label{define:strong}
A pair of linear orders $a_1<\dots<a_p$ on $A$ and $b_1<\dots<b_q$ on $B$ is a \emph{strong ordering} of a bipartite graph $\Lambda=(A\sqcup B,E)$ if \emph{the endpoints of any two crossing edges span a 4-cycle}.
Equivalently, for all $i<i'$ and $j<j'$,
\begin{equation}
  \begin{array}{c@{\qquad}c@{\qquad}c}
    \crossingDiagram{} & \Longrightarrow &
    \crossingDiagram{\draw[edgeComp] (ai)--(bj) (ai')--(bj');} \\[3pt]
    a_ib_{j'},\,a_{i'}b_j\in E & \Longrightarrow & a_ib_j,\,a_{i'}b_{j'}\in E .
  \end{array}
  \label{eq:strong}
\end{equation}
\end{define}

\begin{define}[Bipartite permutation graph]
\label{define:bpg}
A bipartite graph is a \emph{bipartite permutation graph} if it admits a strong ordering~\cite{spinrad-brandstadt-stewart}.
\end{define}
\end{minipage}
\medskip

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  vertex/.style={minimum size=5.9mm,font=\small}]
  \node at (2.80,2.42) {(a) One path, two orders};
  \foreach \x/\id/\leftB/\rightB in {0/s/2/4,3.90/t/4/2} {
    \node[vA,vertex] (\id1) at (\x,1.53) {$1$};
    \node[vA,vertex] (\id3) at (\x+1.70,1.53) {$3$};
    \node[vB,vertex] (\id\leftB) at (\x,0) {$\leftB$};
    \node[vB,vertex] (\id\rightB) at (\x+1.70,0) {$\rightB$};
  }
  \draw[edgeDark] (s1)--(s2) (s2)--(s3) (s3)--(s4);
  \draw[edgeDark] (t1)--(t2) (t3)--(t4);
  \draw[edgeComp] (t3)--(t2);
  \path (t1)--(t4) node[midway,BrickRed,font=\large] {$\boldsymbol{\times}$};
  \node at (0.85,-0.89) {$\checkmark$ No crossing};
  \node[BrickRed] at (4.75,-0.89) {$\boldsymbol{\times}$ Missing $1$--$4$};

  \begin{scope}[xshift=8.42cm]
    \foreach \i/\toprail/\botrail in {1/u/v,2/v/u,3/u/v,4/v/u} {
      \node[vA,label={[vLbl]above:$\toprail_\i$}] (ba\i) at ({(\i-1)*1.65},1.53) {};
      \node[vB,label={[vLbl]below:$\botrail_\i$}] (bb\i) at ({(\i-1)*1.65},0) {};
    }
    \draw[edgeN] (ba1)--(bb1) (ba1)--(bb2) (ba2)--(bb1)
                 (ba4)--(bb4) (ba4)--(bb3) (ba3)--(bb4);
    \draw[edgeDark] (ba2)--(bb3) (ba3)--(bb2);
    \draw[edgeComp] (ba2)--(bb2) (ba3)--(bb3);
    \node at (2.475,2.42) {(b) Four-rung ladder};
    \node at (2.475,-0.89) {$\checkmark$ Both sides present};
  \end{scope}
\end{tikzpicture}
\caption{A strong ordering ($\checkmark$) requires both side edges at every crossing.
These edges are shown in blue for the highlighted crossings.
(a)~Both drawings show the path $1$--$2$--$3$--$4$.
The numbers label vertices, and the order runs from left to right.
Swapping $2$ and $4$ makes $1$--$2$ and $3$--$4$ cross, but $1$--$4$ is missing.
(b)~The two rows list the white and gray vertices of \cref{fig:ladder-pairs} in a strong ordering.
The blue rungs complete the 4-cycle for the crossing rail edges $u_2u_3$ and $v_2v_3$.}
\label{fig:strong-ordering}
\end{figure}

A path has no 4-cycle, so its strong orderings are precisely those without crossings.
In \cref{fig:strong-ordering}(a), $1<3$ in $A$ and $2<4$ in $B$ give a strong ordering but leave open which of $2$ and $3$ comes first on the spin chain (\cref{sec:chains}).
On the ladder the rail labels $u_j,v_j$ stay fixed when we arrange the vertices by part as in \cref{fig:strong-ordering}(b).
The orders are $u_1<v_2<u_3<v_4$ in $A$ and $v_1<u_2<v_3<u_4$ in $B$.
Vertices in opposite parts are adjacent precisely when their rung indices differ by at most one.

We will use two immediate consequences of \eqref{eq:strong}.
\begin{itemize}
  \item \emph{Heredity:} deleting any vertex set $W\subseteq A\sqcup B$ leaves the induced orderings on $A\setminus W$ and $B\setminus W$ as a strong ordering of $\Lambda-W$.
  \item \emph{Non-crossing matchings:} no two edges of an induced matching $M$ can cross, since their crossing would force the two completing edges in \eqref{eq:strong}.
  Every induced matching $M\in\mathcal{M}_k(\Lambda)$ is therefore uniquely ordered as
  \begin{equation}
    M=\{a_{i_1}b_{j_1},\dots,a_{i_k}b_{j_k}\},
    \qquad
    i_1<\dots<i_k,\qquad j_1<\dots<j_k .
    \label{eq:monotone-matching}
  \end{equation}
  For example, the rungs $u_1v_1$ and $u_3v_3$ form an induced matching in \cref{fig:strong-ordering}(b).
\end{itemize}
On any connected bipartite permutation graph, the neighbors of each $a_i$ form a consecutive interval $\{b_j:l_i\le j\le r_i\}$ whose endpoints are nondecreasing, $l_1\le\dots\le l_p$ and $r_1\le\dots\le r_p$~\cite{spinrad-brandstadt-stewart}.
In \cref{fig:strong-ordering}(b) the second vertex $v_2$ of $A$ has neighbors $v_1,u_2,v_3$, so $[l_2,r_2]=[1,3]$.

\section{Commuting charges}
\label{sec:charges}

On a bipartite permutation graph, the crossing rule \eqref{eq:strong} directly forces every induced-matching charge to commute with both supercharges $Q_A$ and $Q_B$.

\begin{thm}[Supercharge commutation]
\label{thm:commuting}
On every bipartite permutation graph $\Lambda=(A\sqcup B,E)$,
\begin{equation}
  [Q_A,\mathcal{Q}^{(k)}]=[Q_B,\mathcal{Q}^{(k)}]=0
  \qquad (k\ge0) .
  \label{eq:supercharge-commuting}
\end{equation}
\end{thm}

\begin{proof}
Fix $v\in A$ and an induced matching $M\in\mathcal{M}_k(\Lambda)$ with endpoint sets $U_A\subseteq A$ and $U_B\subseteq B$, and write $h_M=\prod_{e\in M}h_e$.
If $v\in U_A$, then $q_v$ commutes with itself and with its matching partner in $U_B$, and anticommutes with the remaining $2k-2$ vertex operators in $h_M$, so $[q_v,h_M]=0$.
If $v\notin U_A$, then $v$ has no neighbors in $U_A$; writing $N(v)=\{w:vw\in E\}$, the operator $q_v$ commutes with the $|N(v)\cap U_B|$ adjacent operators in $h_M$ and anticommutes with the other $2k-|N(v)\cap U_B|$ operators, so $\{q_v,h_M\}=0$ precisely when $|N(v)\cap U_B|$ is odd.

We claim that $|N(v)\cap U_B|\le 2$.
Suppose to the contrary that $v$ is adjacent to three matching endpoints $b_{j_1},b_{j_2},b_{j_3}\in U_B$, belonging to edges $a_{i_1}b_{j_1},a_{i_2}b_{j_2},a_{i_3}b_{j_3}\in M$.
By \eqref{eq:monotone-matching}, we may order them so that $i_1<i_2<i_3$ and $j_1<j_2<j_3$.
Since $v\notin U_A$, we have $v\neq a_{i_2}$.
If $v<a_{i_2}$, then the edges $vb_{j_3}$ and $a_{i_2}b_{j_2}$ cross ($v<a_{i_2}$ and $j_2<j_3$), so \eqref{eq:strong} forces $a_{i_2}b_{j_3}\in E$; if $v>a_{i_2}$, then $a_{i_2}b_{j_2}$ and $vb_{j_1}$ cross ($a_{i_2}<v$ and $j_1<j_2$), so \eqref{eq:strong} forces $a_{i_2}b_{j_1}\in E$.
Both cases contradict that $M$ is an induced matching.

Every anticommuting pair $(v,M)$ in $[Q_A,\mathcal{Q}^{(k)}]$ therefore has a unique neighbor $b\in N(v)\cap U_B$, matched to some $a\in U_A$.
Replacing $ab$ by $vb$ yields an induced matching $M'=(M\setminus\{ab\})\cup\{vb\}\in\mathcal{M}_k(\Lambda)$ for which $a\in A\setminus U_A(M')$ has unique neighbor $b$ in $U_B(M')$.
The pairing $(v,M)\leftrightarrow(a,M')$ is a fixed-point-free involution with equal coupling products, and $q_v,q_a$ both commute with $h_{M\setminus\{ab\}}$, so each pair cancels by
\begin{equation}
  q_v(q_aq_b)+q_a(q_vq_b)=\{q_v,q_a\}\,q_b=0 .
  \label{eq:exchange}
\end{equation}
Thus $[Q_A,\mathcal{Q}^{(k)}]=0$, and exchanging $A$ and $B$ gives $[Q_B,\mathcal{Q}^{(k)}]=0$.
\end{proof}

Since $2H=\{Q_A,Q_B\}$, conservation of every charge follows immediately.

\begin{cor}[Conservation of the charges]
\label{cor:commuting}
On every bipartite permutation graph $\Lambda$,
\begin{equation}
  [H,\mathcal{Q}^{(k)}]=0
  \qquad (k\ge0) .
  \label{eq:conservation}
\end{equation}
\end{cor}

\begin{thm}[Mutual commutativity of the charges]
\label{thm:mutual}
On every bipartite permutation graph $\Lambda$,
\begin{equation}
  [\mathcal{Q}^{(j)},\mathcal{Q}^{(k)}]=0
  \qquad (j,k\ge0) .
  \label{eq:mutual-commuting}
\end{equation}
\end{thm}

In terms of the transfer matrix \eqref{eq:charges}, \eqref{eq:mutual-commuting} reads $[T(u),T(w)]=0$.
Because \eqref{eq:conservation} passes to every induced subgraph, the Jacobi identity and induction on the number of vertices establish \cref{thm:mutual} (\cref{app:commuting}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \begin{scope}[xshift=0cm,yshift=0cm]
    \node[vA,label={[vLbl]145:$o$}]         (o)  at (0,0.25)        {};
    \node[vB,label={[vLbl]left:$x_1$}]      (x1) at (0,1.23)        {};
    \node[vA,label={[vLbl]above:$y_1$}]     (y1) at (0,2.21)        {};
    \node[vB,label={[vLbl]above left:$x_2$}]  (x2) at (-0.85,-0.24) {};
    \node[vA,label={[vLbl]below left:$y_2$}]  (y2) at (-1.70,-0.73) {};
    \node[vB,label={[vLbl]above right:$x_3$}] (x3) at ( 0.85,-0.24) {};
    \node[vA,label={[vLbl]below right:$y_3$}] (y3) at ( 1.70,-0.73) {};
    \begin{scope}[on background layer]
      \draw[edgeK] (o)  -- node[right=2pt,eLbl,RoyalBlue!90!black] {$e_1$} (x1);
      \draw[edgeK] (o)  -- node[pos=0.60,below right=1.5pt,eLbl,RoyalBlue!90!black] {$e_2$} (x2);
      \draw[edgeK] (o)  -- node[pos=0.60,below left=1.5pt,eLbl,RoyalBlue!90!black] {$e_3$} (x3);
      \draw[edgeM] (x1) -- node[right=2pt,eLbl,BrickRed]  {$f_1$} (y1);
      \draw[edgeM] (x2) -- node[below right=1pt,eLbl,BrickRed]  {$f_2$} (y2);
      \draw[edgeM] (x3) -- node[below left=1pt,eLbl,BrickRed] {$f_3$} (y3);
    \end{scope}
    \node at (0,-1.72) {(a) Subdivided claw in $\Lambda$};
  \end{scope}

  \draw[mapArrow] (2.45,0.45) -- node[above=2pt,font=\scriptsize,text=black!75] {in $G$ and $L(\Lambda)^2$} (4.25,0.45);

  \begin{scope}[xshift=6.55cm,yshift=0.62cm]
    \node[eBlue,label={[vLbl,RoyalBlue!90!black,label distance=3pt]-90:$e_1$}] (ce1) at (90:0.92)  {};
    \node[eBlue,label={[vLbl,RoyalBlue!90!black,label distance=3pt]30:$e_2$}]  (ce2) at (210:0.92) {};
    \node[eBlue,label={[vLbl,RoyalBlue!90!black,label distance=3pt]150:$e_3$}] (ce3) at (330:0.92) {};
    \node[eRed,label={[vLbl,BrickRed]above:$f_1$}]                             (cf1) at (90:1.96)  {};
    \node[eRed,label={[vLbl,BrickRed]below left:$f_2$}]                        (cf2) at (210:1.96) {};
    \node[eRed,label={[vLbl,BrickRed]below right:$f_3$}]                       (cf3) at (330:1.96) {};
    \begin{scope}[on background layer]
      \foreach \idx in {1,2,3} \draw[edgeN] (ce\idx)--(cf\idx);
      \foreach \i/\j/\k in {1/2/3,2/3/1,3/1/2} {
        \draw[edgeN,preaction={draw=white,line width=2.8pt}] (cf\i) to[bend right=38] (ce\j);
        \draw[edgeN,preaction={draw=white,line width=2.8pt}] (cf\i) to[bend left=38] (ce\k);
      }
      \draw[RoyalBlue,line width=1.35pt] (ce1)--(ce2)--(ce3)--(ce1);
    \end{scope}
    \node at (0,-2.34) {(b) Three claws in $G$ and $L(\Lambda)^2$};
  \end{scope}
\end{tikzpicture}
\caption{The sole obstruction to commuting charges on bipartite graphs (\cref{prop:bipartite-iff}).
(a)~The subdivided claw ($K_{1,3}$ with each edge subdivided once), with its unique three-edge induced matching $\{f_1,f_2,f_3\}$ (red); white and gray vertices mark the bipartition.
(b)~In both $G$ and $L(\Lambda)^2$, the inner edges $e_1,e_2,e_3$ form a triangle of claw centers sharing the independent leaves $f_1,f_2,f_3$ (\cref{lem:claw}).}
\label{fig:claw}
\end{figure}

For general bipartite graphs, the only obstruction to \eqref{eq:supercharge-commuting}--\eqref{eq:mutual-commuting} is the subdivided claw, $K_{1,3}$ with each edge subdivided once (\cref{fig:claw}(a)).

\begin{prop}[Necessary and sufficient condition on bipartite graphs]
\label{prop:bipartite-iff}
On any finite bipartite graph $\Lambda=(A\sqcup B,E)$, the induced-matching charges mutually commute ($[\mathcal{Q}^{(j)},\mathcal{Q}^{(k)}]=0$ for all $j,k\ge0$) for all vertex couplings if and only if $\Lambda$ contains no induced subdivided claw (\cref{fig:claw}(a)).
\end{prop}

\begin{proof}
If $\Lambda$ contains no induced subdivided claw, then in the proof of \cref{thm:commuting} three matching edges adjacent to $v\notin U_A$ would induce a subdivided claw centered at $v$, so the same endpoint exchange gives $[Q_A,\mathcal{Q}^{(k)}]=[Q_B,\mathcal{Q}^{(k)}]=0$, hence $[H,\mathcal{Q}^{(k)}]=0$, and mutual commutativity follows from the induction in \cref{app:commuting}.
Conversely, if $\Lambda$ contains an induced subdivided claw on vertex set $W$, set all couplings outside $W$ to zero.
The three outer edges $f_1,f_2,f_3$ in \cref{fig:claw}(a) form the unique three-edge induced matching on $W$, and the generator of the inner edge $e_1=ox_1$ anticommutes with $h_{f_1}h_{f_2}h_{f_3}$.
Only $e_1$ contributes the coupling monomial $c_{x_1}\prod_{w\in W}c_w$ to $[H,\mathcal{Q}^{(3)}]$, so $[H,\mathcal{Q}^{(3)}]\neq0$.
\end{proof}

In fact, the proof shows that conserving $\mathcal{Q}^{(3)}$ alone ($[H,\mathcal{Q}^{(3)}]=0$ for all vertex couplings) already excludes the subdivided claw and therefore implies both supercharge commutation \eqref{eq:supercharge-commuting} and mutual commutativity \eqref{eq:mutual-commuting} for all $j,k\ge0$.

On a tree, excluding the subdivided claw leaves the caterpillars, precisely the trees whose frustration graph $G=L(\Lambda)^2$ is claw-free, recovering the conservation law of Ref.~\cite{fermions-behind-the-disguise} together with its converse.
For the square ladder, \cref{cor:commuting,thm:mutual} recover Eqs.~(3.21) and~(3.22) of Ref.~\cite{sajat-FP-model}.
\Cref{lem:claw} in \cref{app:commuting} characterizes the subdivided claw directly in terms of edge generators as in \cref{fig:claw}(b).

\section{Edge operator and inversion relation}
\label{sec:inversion}

The Krylov construction in \cref{sec:spectrum} starts from an operator $\chi_v$ that changes the sign of a single generator $q_v$.
We can always use the first vertex $v=a_1$ of a strong ordering.
To find all possible choices, we first consider an arbitrary bipartite graph.

\begin{define}[Edge operator]
\label{define:edge-operator}
At any vertex $v$ we can adjoin a \emph{sign flip}, a Hermitian involution $\chi_v$ satisfying
\begin{equation*}
  \chi_v q_w\chi_v=
  \begin{cases}
    -q_w & (w=v),\\
    \phantom{-}q_w & (w\ne v).
  \end{cases}
\end{equation*}
We call $\chi_v$ an \emph{edge operator} at $v$ if the boundary identity
\begin{equation}
  [\chi_v,T_\Lambda(u)]=\frac u2\,\bigl\{[H,\chi_v],T_\Lambda(u)\bigr\}
  \label{eq:boundary}
\end{equation}
holds for all real vertex couplings $c_w$.
\end{define}

Here \emph{edge} refers to the boundary of a chain.
In the spin representation of \cref{sec:modulated}, the Pauli $Z$ at $v$ implements the sign flip for any $v$.

Conjugating by $\chi_v$ reverses $h_{xy}=q_xq_y$ precisely on the star $\delta(v)=\{vw:w\in N(v)\}$.
The generators on a star pairwise anticommute, so for every $v$
\begin{equation}
  H_v=\sum_{e\in\delta(v)}b_eh_e,\qquad
  [H,\chi_v]=2H_v\chi_v,\qquad
  H_v^2=\sum_{e\in\delta(v)}b_e^2 .
  \label{eq:Hv}
\end{equation}
Each induced matching uses at most one edge at $v$, so its term changes sign exactly when it covers $v$.
The unchanged terms sum to $T_{\Lambda-v}$, giving
\begin{equation}
  \chi_v T_\Lambda(u)\chi_v=2T_{\Lambda-v}(u)-T_\Lambda(u) .
  \label{eq:reflection}
\end{equation}

\begin{prop}[Choice of the vertex]
\label{prop:boundary}
Let $\Lambda$ be a finite simple bipartite graph with edge weights $b_{xy}=c_xc_y$.
Then $\chi_v$ is an edge operator if and only if neither of the following configurations occurs (\cref{fig:forbidden-vertices}).
\begin{enumerate}
  \item[(a)] The vertex $v$ is the center of an induced five-vertex path.
  \item[(b)] The vertex $v$ lies outside such a path and its only neighbor on the path is the center.
\end{enumerate}
In this case the transfer matrix obeys the deletion recursion
\begin{equation}
  T_\Lambda(u)=T_{\Lambda-v}(u)-\frac u2\,\bigl\{H_v,T_{\Lambda-v}(u)\bigr\} .
  \label{eq:recursion}
\end{equation}
\end{prop}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.08cm,y=1cm,font=\small,
  marked/.style={draw=BrickRed!95!black,line width=1.3pt,double=white,double distance=1.1pt}]
  \foreach \panel/\shiftx in {a/0,b/6.65} {
    \begin{scope}[xshift=\shiftx cm]
      \node at (-0.82,0) {(\panel)};
      \draw[edgeK] (0,0) -- node[below=2pt,eLbl,RoyalBlue!90!black] {$f$} (1,0);
      \draw[edgeK] (3,0) -- node[below=2pt,eLbl,RoyalBlue!90!black] {$g$} (4,0);
      \draw[edgeN] (1,0) -- (3,0);
      \foreach \x in {0,4} \node[vA] at (\x,0) {};
      \foreach \x in {1,3} \node[vB] at (\x,0) {};
    \end{scope}
  }
  \node[vA,marked] at (2,0) {};
  \node[BrickRed!85!black] at (2,0.42) {$v$};
  \begin{scope}[xshift=6.65cm]
    \draw[edgeN] (2,0) -- (2,0.85);
    \node[vA] at (2,0) {};
    \node[vLbl] at (2,-0.33) {$w$};
    \node[vB,marked] at (2,0.85) {};
    \node[BrickRed!85!black] at (2.38,0.85) {$v$};
  \end{scope}
\end{tikzpicture}
\caption{The two forbidden positions of $v$ (double circle).
Both drawings are induced subgraphs, with the two parts interchangeable.
The outer edges $f,g$ form an induced matching in both cases.
Additional neighbors outside the drawing are allowed.}
\label{fig:forbidden-vertices}
\end{figure}

On the five-vertex path $P_5$ itself, all vertices except the middle one give edge operators.
In (b) even the leaf $v$ fails the criterion.

\paragraph{Choosing the first vertex.}
On a bipartite permutation graph, take $v=a_1$, the first vertex of $A$ in a strong ordering.
The crossing rule \eqref{eq:strong} excludes both configurations at $a_1$ (\cref{lem:strong} in \cref{app:inversion}).
Exchanging the parts or reversing both orders gives the other choices $b_1,a_p,b_q$.
For example, in \cref{fig:strong-ordering}(b), $a_1=u_1$ and $\chi_{u_1}$ reverses the signs of the rung $h_{u_1v_1}$ and the rail term $h_{u_1u_2}$.
At each corner, \eqref{eq:boundary} recovers Eq.~(5.4) of Ref.~\cite{sajat-FP-model}.

\paragraph{Relation to simplicial cliques.}
For a nonempty star $K=\delta(v)$, the criterion in \cref{prop:boundary} is equivalent to the following variant of the simplicial clique condition of Ref.~\cite{fermions-behind-the-disguise}.
\begin{equation}
  K\text{ is a clique in }G,\qquad
  N_G(e)\setminus K\text{ is a clique in }L(\Lambda)^2\quad(e\in K).
  \label{eq:cut-condition}
\end{equation}
The first condition holds for every star.
The second says that for each $e\in K$, an induced matching of $\Lambda-v$ contains at most one edge whose generator anticommutes with $h_e$.
On a tree, $G=L(\Lambda)^2$ and this is precisely the usual simplicial clique condition.
We prove the equivalence and \cref{prop:boundary} in \cref{app:inversion}.

The construction of edge operators extends from a single vertex to a set $S$ of vertices.
Let $\chi_S$ be a Hermitian involution that reverses the signs of the $q_v$ with $v\in S$ and leaves the others unchanged.
In the spin representation \eqref{eq:jw-majorana}, we can take $\chi_S=\prod_{v\in S}Z_v$.
Conjugation by $\chi_S$ changes the sign of $h_{xy}=q_xq_y$ precisely on the cut $\delta(S)$, the set of edges with exactly one endpoint in $S$.
If $K=\delta(S)$ satisfies \eqref{eq:cut-condition}, then $\chi_S$ satisfies the boundary identity \eqref{eq:boundary} for all real vertex couplings.
As we show in \cref{app:inversion}, this sufficient condition applies to any finite simple bipartite graph with $b_{xy}=c_xc_y$.

\paragraph{Inversion.}
Commuting charges alone do not guarantee scalar inversion.
On the 6-cycle $C_6$ the charges commute, yet $T(u)T(-u)$ contains three non-scalar terms of order $u^4$.

\begin{thm}[Inversion relation]
\label{thm:inversion}
For every bipartite permutation graph $\Lambda$ and all vertex couplings,
\begin{equation}
  T_\Lambda(u)\,T_\Lambda(-u)=P_\Lambda(u^2)\,1 .
  \label{eq:inversion}
\end{equation}
\end{thm}

\Cref{app:inversion} proves \cref{thm:inversion} by induction on the number of vertices.
The key step is to apply \eqref{eq:recursion} at $a_1$ and $b_1$ to exclude terms odd in $q_{a_1}$ or $q_{b_1}$ from $T_\Lambda(u)T_\Lambda(-u)$.
On the square ladder, \cref{thm:inversion} recovers the inversion relation~(4.3) of Ref.~\cite{sajat-FP-model}.

\section{Free-fermion modes, spectrum, and edge dynamics}
\label{sec:spectrum}

Repeated commutators of an edge operator with $H$ generate an operator Krylov space~\cite{unified-graph-th,sajat-ffd-corr}.
To construct the free-fermion modes, we derive a transfer-matrix representation of the Krylov generating function~\cite{fukai2026paths} from commutativity (\cref{thm:mutual}), the boundary identity \eqref{eq:boundary}, and the inversion relation (\cref{thm:inversion}).
Throughout this section, let $\Lambda$ be a connected bipartite permutation graph with at least one edge.
Choose any vertex $v$ satisfying the criterion in \cref{prop:boundary}, for instance $v=a_1$.

\begin{define}[Krylov basis and generating function]
\label{define:krylov}
Starting from $\phi_0=\chi_v$, define the Krylov basis recursively by
\begin{equation}
  \phi_{j+1}=\frac12[H,\phi_j]
  \qquad (j\ge0),
  \label{eq:krylov-basis}
\end{equation}
and define its generating function as the formal power series
\begin{equation}
  \Phi_\Lambda(u)=\sum_{j=0}^\infty u^j\phi_j .
  \label{eq:krylov}
\end{equation}
\end{define}

By \eqref{eq:krylov-basis}, $\Phi_\Lambda(u)$ satisfies the commutator equation
\begin{equation}
  \frac u2\bigl[H,\Phi_\Lambda(u)\bigr]=\Phi_\Lambda(u)-\chi_v,
  \qquad
  \Phi_\Lambda(0)=\chi_v ,
  \label{eq:krylov-eq}
\end{equation}
and is the unique formal power series doing so: the difference $\Delta\Phi(u)=\sum_{n\ge0}u^nc_n$ of two solutions obeys $c_{n+1}=\frac12[H,c_n]$ with $c_0=0$, forcing $c_n=0$ for all $n\ge0$~\cite{fukai2026paths}.
Notice also that $\phi_j^\dagger=(-1)^j\phi_j$, so $\Phi_\Lambda(u)^\dagger=\Phi_\Lambda(-u)$ for real $u$.

\begin{thm}[Transfer-matrix formula for $\Phi_\Lambda(u)$]
\label{thm:Phi-transfer}
The Krylov generating function is given explicitly by
\begin{equation}
  \Phi_\Lambda(u)
  =\frac12\left(\chi_v+\frac{T_\Lambda(-u)\,\chi_v\,T_\Lambda(u)}{P_\Lambda(u^2)}\right)
  =T_\Lambda(u)^{-1}T_{\Lambda-v}(u)\,\chi_v
  =\chi_v\,T_{\Lambda-v}(-u)\,T_\Lambda(-u)^{-1} .
  \label{eq:Phi-transfer}
\end{equation}
\end{thm}

\begin{proof}
Set $\widetilde{\Phi}_\Lambda(u)=\frac12\bigl(\chi_v+T_\Lambda(-u)\chi_vT_\Lambda(u)/P_\Lambda(u^2)\bigr)$, which satisfies $\widetilde{\Phi}_\Lambda(0)=\chi_v$.
Using $[H,T_\Lambda(\pm u)]=0$, the inversion relation \eqref{eq:inversion}, and the boundary identity \eqref{eq:boundary}, we obtain
\begin{align*}
  \frac u2\bigl[H,\widetilde{\Phi}_\Lambda(u)\bigr]
  &=\frac{u}{4P_\Lambda(u^2)}\,T_\Lambda(-u)\,\bigl\{[H,\chi_v],T_\Lambda(u)\bigr\}\\*
  &=\frac{1}{2P_\Lambda(u^2)}\,T_\Lambda(-u)\,[\chi_v,T_\Lambda(u)]
  =\widetilde{\Phi}_\Lambda(u)-\chi_v ,
\end{align*}
so uniqueness of \eqref{eq:krylov-eq} yields $\Phi_\Lambda(u)=\widetilde{\Phi}_\Lambda(u)$.

By \eqref{eq:reflection}, $\{\chi_v,T_\Lambda(u)\}=2T_{\Lambda-v}(u)\chi_v$ and $\{\chi_v,T_\Lambda(-u)\}=2\chi_vT_{\Lambda-v}(-u)$.
Using \eqref{eq:inversion} to write $T_\Lambda(\pm u)^{-1}=T_\Lambda(\mp u)/P_\Lambda(u^2)$ gives
\begin{equation*}
  \Phi_\Lambda(u)
  =\frac{T_\Lambda(-u)}{2P_\Lambda(u^2)}\{\chi_v,T_\Lambda(u)\}
  =T_\Lambda(u)^{-1}T_{\Lambda-v}(u)\,\chi_v,
\end{equation*}
and similarly $\Phi_\Lambda(u)=\frac{1}{2P_\Lambda(u^2)}\{\chi_v,T_\Lambda(-u)\}T_\Lambda(u)=\chi_vT_{\Lambda-v}(-u)T_\Lambda(-u)^{-1}$.
\end{proof}

\begin{thm}[Anticommutator of the Krylov generating function]
\label{thm:Phi-anticomm}
The Krylov generating function satisfies
\begin{equation}
  \bigl\{\Phi_\Lambda(u),\chi_v\bigr\}
  =2\,\frac{P_{\Lambda-v}(u^2)}{P_\Lambda(u^2)}\,1 ,
  \label{eq:Phi-chi-anticomm}
\end{equation}
and for arbitrary parameters $u,w$,
\begin{equation}
  \bigl\{\Phi_\Lambda(u),\Phi_\Lambda(w)\bigr\}
  =\frac{2}{u+w}\left(u\,\frac{P_{\Lambda-v}(u^2)}{P_\Lambda(u^2)}+w\,\frac{P_{\Lambda-v}(w^2)}{P_\Lambda(w^2)}\right)1 .
  \label{eq:Phi-anticomm}
\end{equation}
\end{thm}

\begin{proof}
Using $\Phi_\Lambda(u)=P_\Lambda(u^2)^{-1}T_\Lambda(-u)T_{\Lambda-v}(u)\chi_v$ from \eqref{eq:Phi-transfer} together with $[\chi_v,T_{\Lambda-v}(u)]=0$, reflection \eqref{eq:reflection} at $-u$, and inversion \eqref{eq:inversion} on $\Lambda-v$, we find
\begin{equation*}
  \bigl\{\Phi_\Lambda(u),\chi_v\bigr\}
  =\frac{\bigl(T_\Lambda(-u)+\chi_vT_\Lambda(-u)\chi_v\bigr)T_{\Lambda-v}(u)}{P_\Lambda(u^2)}
  =\frac{2T_{\Lambda-v}(-u)T_{\Lambda-v}(u)}{P_\Lambda(u^2)}
  =2\,\frac{P_{\Lambda-v}(u^2)}{P_\Lambda(u^2)}\,1 ,
\end{equation*}
proving \eqref{eq:Phi-chi-anticomm}.

Following Ref.~\cite{fukai2026paths}, we show by induction on $i+j$ that every Krylov anticommutator $\{\phi_i,\phi_j\}$ is scalar and obeys
\begin{equation}
  \{\phi_i,\phi_j\}
  =2(-1)^j\,[u^{i+j}]\,\frac{P_{\Lambda-v}(u^2)}{P_\Lambda(u^2)}\,1 ,
  \label{eq:krylov-basis-anticomm}
\end{equation}
where $[u^n]$ extracts the coefficient of $u^n$.
Because $P_{\Lambda-v}(u^2)/P_\Lambda(u^2)$ is an even series in $u$, \eqref{eq:Phi-chi-anticomm} yields \eqref{eq:krylov-basis-anticomm} whenever $i=0$ or $j=0$.
For $i,j\ge1$, applying $[H,\{A,B\}]=\{[H,A],B\}+\{A,[H,B]\}$ to \eqref{eq:krylov-basis} gives
\begin{equation*}
  \{\phi_i,\phi_j\}
  =\tfrac12\bigl[H,\{\phi_{i-1},\phi_j\}\bigr]-\{\phi_{i-1},\phi_{j+1}\}
  =-\{\phi_{i-1},\phi_{j+1}\},
\end{equation*}
since $\{\phi_{i-1},\phi_j\}$ has smaller index sum and is scalar by induction.
Repeating this step $i$ times reaches $(-1)^i\{\phi_0,\phi_{i+j}\}$, which equals \eqref{eq:krylov-basis-anticomm} because the coefficient vanishes unless $i+j$ is even, in which case $(-1)^i=(-1)^j$.

By \eqref{eq:krylov-basis-anticomm}, every coefficient in $\{\Phi_\Lambda(u),\Phi_\Lambda(w)\}=\sum_{i,j\ge0}u^iw^j\{\phi_i,\phi_j\}$ is scalar, and hence $[H,\{\Phi_\Lambda(u),\Phi_\Lambda(w)\}]=0$.
Expanding with \eqref{eq:krylov-eq} gives
\begin{align*}
  0&=\frac{uw}{2}\Bigl(\bigl\{[H,\Phi_\Lambda(u)],\Phi_\Lambda(w)\bigr\}+\bigl\{\Phi_\Lambda(u),[H,\Phi_\Lambda(w)]\bigr\}\Bigr)\\
   &=w\bigl\{\Phi_\Lambda(u)-\chi_v,\Phi_\Lambda(w)\bigr\}+u\bigl\{\Phi_\Lambda(u),\Phi_\Lambda(w)-\chi_v\bigr\}\\
   &=(u+w)\bigl\{\Phi_\Lambda(u),\Phi_\Lambda(w)\bigr\}-u\bigl\{\Phi_\Lambda(u),\chi_v\bigr\}-w\bigl\{\chi_v,\Phi_\Lambda(w)\bigr\} .
\end{align*}
Substituting \eqref{eq:Phi-chi-anticomm} and dividing by $u+w$ yields \eqref{eq:Phi-anticomm}.
\end{proof}

The poles of $\Phi_\Lambda(u)$ are determined by the roots of $P_\Lambda(x)$ (\cref{app:generic}).

\begin{prop}[Simple positive roots of $P_\Lambda$]
\label{prop:roots}
For generic couplings, $P_\Lambda$ has $d$ simple positive roots $u_1^2,\dots,u_d^2$ ($u_k>0$), the poles of $\Phi_\Lambda(u)$ are precisely $\pm u_1,\dots,\pm u_d$, all simple, and each root satisfies
\begin{equation}
  P_{\Lambda-v}(u_k^2)\,P_\Lambda'(u_k^2)<0 .
  \label{eq:root-sign}
\end{equation}
For arbitrary real couplings, every finite root of $P_\Lambda$ is positive.
\end{prop}

\begin{define}[Free-fermion modes]
\label{define:modes}
For generic couplings, let $u_1^2,\dots,u_d^2$ ($u_k>0$) be the simple positive roots of $P_\Lambda$ from \cref{prop:roots}, and set $u_{-k}=-u_k$ and $\epsilon_k=1/u_k$ ($k=1,\dots,d$).
For $k=\pm1,\dots,\pm d$, define the \emph{free-fermion modes}
\begin{align}
  \Psi_k
  &=\frac{1}{\mathcal{N}_k}\lim_{u\to u_k}P_\Lambda(u^2)\,\Phi_\Lambda(u)
   =\frac{T_\Lambda(-u_k)\,\chi_v\,T_\Lambda(u_k)}{2\mathcal{N}_k},
  \label{eq:modes}\\
  \mathcal{N}_k
  &=2\sqrt{-u_k^2\,P_{\Lambda-v}(u_k^2)\,P_\Lambda'(u_k^2)}>0 ,
  \notag
\end{align}
where $\mathcal{N}_{-k}=\mathcal{N}_k$ (positive by \eqref{eq:root-sign}), and the second equality follows from \eqref{eq:Phi-transfer} because $P_\Lambda(u_k^2)=0$.
\end{define}

The second expression in \eqref{eq:modes} has the same form as the modes in Refs.~\cite{fendley-fermions-in-disguise,fermions-behind-the-disguise,sajat-FP-model}.
As in Ref.~\cite{fukai2026paths}, the ladder and canonical anticommutation relations follow from the generating function (\cref{thm:Phi-transfer,thm:Phi-anticomm}).

\begin{cor}[Ladder and canonical anticommutation relations]
\label{cor:modes}
The modes $\Psi_k$ of \cref{define:modes} satisfy $\Psi_{-k}=\Psi_k^\dagger$ and
\begin{equation}
  [H,\Psi_{\pm k}]=\pm2\epsilon_k\Psi_{\pm k},
  \qquad
  \{\Psi_k,\Psi_l\}=\delta_{k,-l}
  \qquad (k,l=\pm1,\dots,\pm d) .
  \label{eq:car}
\end{equation}
\end{cor}

\begin{proof}
Taking the adjoint in \eqref{eq:modes} with $u_{-k}=-u_k$ and $\mathcal{N}_{-k}=\mathcal{N}_k>0$ gives $\Psi_{-k}=\Psi_k^\dagger$.
Multiplying \eqref{eq:krylov-eq} by $P_\Lambda(u^2)$ and taking $u\to u_k$ (where $P_\Lambda(u_k^2)=0$) yields $\frac{u_k}{2}[H,\Psi_k]=\Psi_k$, giving $[H,\Psi_{\pm k}]=\pm2\epsilon_k\Psi_{\pm k}$.

For the anticommutator, multiplying \eqref{eq:Phi-anticomm} by $P_\Lambda(u^2)P_\Lambda(w^2)/(\mathcal{N}_k\mathcal{N}_l)$ and letting $u\to u_k$, $w\to u_l$ gives
\begin{equation*}
  \{\Psi_k,\Psi_l\}
  =\frac{2}{\mathcal{N}_k\mathcal{N}_l}\lim_{\substack{u\to u_k\\w\to u_l}}
  \frac{u\,P_{\Lambda-v}(u^2)P_\Lambda(w^2)+w\,P_{\Lambda-v}(w^2)P_\Lambda(u^2)}{u+w}\,1 .
\end{equation*}
If $k+l\neq0$, then $u_k+u_l\neq0$ while both $P_\Lambda(u_k^2)$ and $P_\Lambda(u_l^2)$ vanish, so $\{\Psi_k,\Psi_l\}=0$.
For $l=-k$, letting $w\to-u$ in \eqref{eq:Phi-anticomm} and then multiplying by $P_\Lambda(u^2)^2/\mathcal{N}_k^2$ as $u\to u_k$ yields
\begin{align*}
  \bigl\{\Phi_\Lambda(u),\Phi_\Lambda(-u)\bigr\}
  &=2\frac{d}{du}\!\left[u\,\frac{P_{\Lambda-v}(u^2)}{P_\Lambda(u^2)}\right]1 ,\\
  \{\Psi_k,\Psi_{-k}\}
  &=-\frac{4u_k^2\,P_{\Lambda-v}(u_k^2)\,P_\Lambda'(u_k^2)}{\mathcal{N}_k^2}\,1=1 . \qedhere
\end{align*}
\end{proof}

\begin{thm}[Factorization of the transfer matrix and Hamiltonian]
\label{thm:factorization}
In terms of the modes $\Psi_k$ of \cref{define:modes}, the transfer matrix and Hamiltonian factorize as
\begin{equation}
  T_\Lambda(u)=\prod_{k=1}^d\bigl(1-u\epsilon_k[\Psi_k,\Psi_{-k}]\bigr),
  \qquad
  H=\sum_{k=1}^d\epsilon_k\,[\Psi_k,\Psi_{-k}] .
  \label{eq:free}
\end{equation}
\end{thm}

\begin{proof}
Let $F(u)=\prod_{k=1}^d(1-u\epsilon_k C_k)$ with $C_k=[\Psi_k,\Psi_{-k}]$.
By \cref{cor:modes}, the $C_k$ are commuting involutions, so $F(-u)F(u)=\prod_{k=1}^d(1-u^2\epsilon_k^2)\,1=P_\Lambda(u^2)\,1$.
At $u=\pm u_k$, the $k$th factor of $F(-u)$ is $1\pm C_k=2\Psi_{\pm k}\Psi_{\mp k}$, and \eqref{eq:modes} with $T_\Lambda(\pm u_k)T_\Lambda(\mp u_k)=0$ gives $T_\Lambda(\pm u_k)(1\pm C_k)=0$.
Thus $T_\Lambda(u)F(-u)$ and $P_\Lambda(u^2)\,1$ are polynomials of degree at most $2d$ that agree at $u=0$ and at all $2d$ points $\pm u_k$, so $T_\Lambda(u)F(-u)=P_\Lambda(u^2)\,1$.
Multiplying on the right by $F(u)$ and cancelling $P_\Lambda(u^2)$ yields $T_\Lambda(u)=F(u)$, and reading off the coefficient of $-u$ gives $H=\sum_{k=1}^d\epsilon_k C_k$.
\end{proof}

\begin{cor}[Free-fermion spectrum]
\label{cor:spectrum}
Fix a finite-dimensional representation of the $q_w$ and $\chi_v$ on $\mathcal H$.
For arbitrary real vertex couplings, define $\epsilon_k\ge0$ by $z^d P_\Lambda(1/z)=\prod_{k=1}^d(z-\epsilon_k^2)$.
The spectrum of $H$ consists of the sums $\pm\epsilon_1\pm\dots\pm\epsilon_d$, each sign choice counted $\dim\mathcal H/2^d$ times.
\end{cor}

\begin{proof}
For generic couplings, \cref{cor:modes} gives commuting involutions $[\Psi_k,\Psi_{-k}]$ whose joint eigenvalues $\sigma_k\in\{\pm1\}$ give the energies $\sum_{k=1}^d\sigma_k\epsilon_k$ by \cref{thm:factorization}.
The operators $\Psi_k$ and $\Psi_{-k}$ are mutual inverses between the $\sigma_k=-1$ and $\sigma_k=+1$ eigenspaces while commuting with $[\Psi_j,\Psi_{-j}]$ for $j\neq k$, so all $2^d$ sign sectors have equal dimension.

The ordered roots of the monic polynomial $z^d P_\Lambda(1/z)$ vary continuously with the couplings and remain nonnegative, with a root at zero for each degree lost by $P_\Lambda$.
The ordered sign sums and the ordered eigenvalues of $H$ are therefore continuous and agree on a dense set, hence everywhere.
\end{proof}

If adjoining $\chi_v$ enlarges the Hilbert space, the original space may realize only a subset of the sign choices, as in the odd-rung square ladder with fixed boundary conditions~\cite{sajat-FP-model}.

Expanding $\Phi_\Lambda(u)$ into its simple poles also decomposes $\chi_v$ into the eigenmodes, together with a Majorana zero mode when present, and determines the real-time edge autocorrelation~\cite{sajat-ffd-corr,fukai2026paths}.
Below we write $\langle X\rangle_\infty$ for the coefficient of the identity in the ordered-monomial expansion of $X$ in the $q_w$ and $\chi_v$; in every spin-chain realization of \cref{sec:chains}, all non-identity ordered monomials are traceless Pauli strings, so $\langle X\rangle_\infty$ coincides with the infinite-temperature average $2^{-N}\operatorname{Tr}(X)$ on $N$ spins.

\begin{prop}[Mode decomposition of $\Phi_\Lambda(u)$ and $\chi_v$]
\label{prop:edge-expansion}
For generic couplings, the generating function $\Phi_\Lambda(u)$ and the edge operator $\chi_v$ decompose as
\begin{equation}
  \Phi_\Lambda(u)=C_0\Psi_0+\sum_{\substack{k=-d\\k\neq0}}^d\frac{C_k}{u_k-u}\,\Psi_k,
  \qquad
  \chi_v=C_0\Psi_0+\sum_{k=1}^d\frac{C_k}{u_k}\,(\Psi_k+\Psi_{-k}),
  \label{eq:edge-mode-expansion}
\end{equation}
where $C_k=-\mathcal{N}_k/\bigl(2u_kP_\Lambda'(u_k^2)\bigr)$ satisfies $C_k^2=-P_{\Lambda-v}(u_k^2)/P_\Lambda'(u_k^2)$ and $C_{-k}=-C_k$, and $C_0\ge0$ is given by
\begin{equation}
  C_0^2=\lim_{x\to\infty}\frac{P_{\Lambda-v}(x)}{P_\Lambda(x)}=1-\sum_{k=1}^d\left(\frac{C_k}{u_k}\right)^2 .
  \label{eq:zero-mode-weight}
\end{equation}
The zero-frequency term $C_0\Psi_0$ is present precisely when $\deg P_{\Lambda-v}=d$, in which case $\Psi_0=C_0^{-1}\lim_{u\to\infty}\Phi_\Lambda(u)$ is a Hermitian Majorana zero mode satisfying $[H,\Psi_0]=0$, $\Psi_0^2=1$, and $\{\Psi_0,\Psi_k\}=0$ for $k\neq0$.
\end{prop}

\begin{proof}
By \eqref{eq:Phi-transfer}, $\deg\bigl(P_\Lambda(u^2)\Phi_\Lambda(u)\bigr)\le2d=\deg P_\Lambda(u^2)$, and by \cref{prop:roots} the poles $u_k$ ($k=\pm1,\dots,\pm d$) are all simple.
Since $P_\Lambda(u^2)=-2u_kP_\Lambda'(u_k^2)(u_k-u)+O((u-u_k)^2)$ near $u=u_k$, comparing with \eqref{eq:modes} identifies the principal part at $u_k$ as $\frac{C_k}{u_k-u}\Psi_k$ with $C_k=-\mathcal{N}_k/(2u_kP_\Lambda'(u_k^2))$, giving $C_k^2=-P_{\Lambda-v}(u_k^2)/P_\Lambda'(u_k^2)$ and $C_{-k}=-C_k$.
Subtracting all principal parts leaves the constant $X_0=\lim_{u\to\infty}\Phi_\Lambda(u)$, and setting $u=0$ in $\Phi_\Lambda(u)=X_0+\sum_{k\neq0}\frac{C_k}{u_k-u}\Psi_k$ yields the expansion of $\chi_v$ via $\Phi_\Lambda(0)=\chi_v$ and $C_{-k}/u_{-k}=C_k/u_k$.

Because $\Phi_\Lambda(u)^\dagger=\Phi_\Lambda(-u)$ for real $u$, letting $u\to\infty$ gives $X_0^\dagger=X_0$.
Setting $w=u$ in \eqref{eq:Phi-anticomm} yields $\Phi_\Lambda(u)^2=\frac{P_{\Lambda-v}(u^2)}{P_\Lambda(u^2)}\,1$, so taking $u\to\infty$ gives $X_0^2=C_0^2\,1$.
Dividing \eqref{eq:krylov-eq} by $u$ and taking $u\to\infty$ gives $[H,X_0]=0$, while multiplying \eqref{eq:Phi-anticomm} by $P_\Lambda(w^2)/\mathcal{N}_k$ and taking $w\to u_k$ and then $u\to\infty$ gives $\{X_0,\Psi_k\}=0$.
Squaring the expansion of $\chi_v$ then gives \eqref{eq:zero-mode-weight}.
If $\deg P_{\Lambda-v}<d$, then $C_0=0$ and $\langle X_0^\dagger X_0\rangle_\infty=\langle X_0^2\rangle_\infty=0$ forces $X_0=0$; otherwise $C_0>0$ and $\Psi_0=X_0/C_0$ has the stated properties.
\end{proof}

\begin{cor}[Edge autocorrelation]
\label{cor:edge-autocorrelation}
For generic couplings, the infinite-temperature autocorrelation of $\chi_v(t)=e^{iHt}\chi_v e^{-iHt}$ is
\begin{equation}
  \bigl\langle\chi_v(t)\chi_v\bigr\rangle_\infty
  =C_0^2+\sum_{k=1}^d\left(\frac{C_k}{u_k}\right)^2\cos(2\epsilon_k t) .
  \label{eq:edge-autocorrelation}
\end{equation}
\end{cor}

\begin{proof}
Only equal basis monomials contribute to the identity coefficient of a product, so this coefficient is cyclic and $\langle\chi_v(t)\chi_v\rangle_\infty=\tfrac12\langle\{\chi_v(t),\chi_v\}\rangle_\infty$.
Inserting \eqref{eq:edge-mode-expansion} with $\Psi_{\pm k}(t)=e^{\pm2i\epsilon_k t}\Psi_{\pm k}$ and using \eqref{eq:car} gives \eqref{eq:edge-autocorrelation}.
\end{proof}

\section{Explicit spin-chain realizations}
\label{sec:chains}

Jordan--Wigner Majoranas anticommute at distinct sites.
To obtain \eqref{eq:q-algebra}, we need to reverse this sign precisely on the edges of $\Lambda$.
We do so one edge at a time by multiplying the Majorana at one end by the local parity operator $Z$ at the other.

Place one spin-$1/2$ at each vertex of a bipartite graph $\Lambda=(A\sqcup B,E)$.
Choose any total order $\prec$ of the spins along an open chain.
Orient the edges independently of $\prec$ and set
\begin{equation}
  \gamma_v=\Biggl(\prod_{r\prec v}Z_r\Biggr)Y_v,
  \qquad
  q_v=\gamma_v\prod_{w:\,v\to w}Z_w .
  \label{eq:jw-majorana}
\end{equation}
The Jordan--Wigner string in $\gamma_v$ includes every spin to the left of $v$, whether in $A$ or $B$.
The second product contributes one $Z_w$ for each arrow $v\to w$.

For $v\prec w$, exchanging $\gamma_v$ and $\gamma_w$ gives a single minus sign from $Y_v$ and the $Z_v$ in $\gamma_w$.
Since $Z_w$ anticommutes with $\gamma_w$ and commutes with $\gamma_u$ for $u\ne w$, an arrow $v\to w$ gives
\begin{equation*}
  (\gamma_v Z_w)\gamma_w=-\gamma_v\gamma_w Z_w=\gamma_w(\gamma_v Z_w).
\end{equation*}
The arrow reverses the exchange sign of just this pair, whichever site comes first.
It adds $Z_w$ to the string at $v$ if $v\prec w$ and cancels it if $w\prec v$.
The $q_v$ are therefore Hermitian involutions satisfying \eqref{eq:q-algebra} for any site order.
No strong ordering is needed to construct the supercharges~\eqref{eq:supercharges} with real couplings $c_v$.

The site order controls the range of $h_{vw}=q_vq_w$.
A strong ordering fixes the order within each row but leaves us free to interleave $A$ and $B$.

For example, take the graph in \cref{fig:site-order} with spins $A_i$ at $a_i$ and $B_j$ at $b_j$.
Direct all edges from $A$ to $B$ and keep each row in index order.
Since $b_5$ is the only neighbor of $a_6$, we have $q_{a_6}=\gamma_{A_6}Z_{B_5}$ and $q_{b_5}=\gamma_{B_5}$.
For $A_6\prec B_5$, the two strings cancel to the left of $A_6$, leaving one $Z$ for each intervening spin.
Thus
\begin{equation*}
  h_{a_6b_5}=
  \begin{cases}
    X_{A_6}Z_{B_1}Z_{B_2}Z_{B_3}Z_{B_4}X_{B_5} & \text{if all $A$ spins precede all $B$ spins},\\
    X_{A_6}X_{B_5} & \text{if $A_6$ immediately precedes $B_5$}.
  \end{cases}
\end{equation*}
The interleaving in \cref{fig:site-order} turns this six-site interaction into a nearest-neighbor term.

For any connected bipartite permutation graph of maximum degree $\Delta$, \cref{sec:modulated} gives an interleaving for which every interaction fits within $2\Delta$ consecutive sites when all edges point from $A$ to $B$.
For the three families in \cref{fig:chains} we first give simpler realizations with $\gamma_j=Z_1\cdots Z_{j-1}Y_j$ for $1\le j\le L$.
The additional boundary spins lie outside these strings.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \begin{scope}[xshift=0.0cm,yshift=0.85cm]
    \node[vA,vHiRing,label={[vLbl]above:$1$}] (p1) at (0.0,0) {};
    \node[vB,label={[vLbl]above:$2$}] (p2) at (1.1,0) {};
    \node[vA,label={[vLbl]above:$3$}] (p3) at (2.2,0) {};
    \node[vB,label={[vLbl]above:$4$}] (p4) at (3.3,0) {};
    \begin{scope}[on background layer,-{Stealth[length=5pt,width=4.5pt]},shorten >=1pt]
      \draw[edgeK] (p1)--node[vLbl,below=2pt] {$Z_2$} (p2);
      \draw[edgeN] (p2)--node[vLbl,below=2pt] {$Z_3$} (p3);
      \draw[edgeN] (p3)--node[vLbl,below=2pt] {$Z_4$} (p4);
    \end{scope}
    \node at (1.65,-1.57) {(a) Path ($H_{\mathrm{FFD}}$)};
  \end{scope}

  \begin{scope}[xshift=4.75cm,yshift=0cm]
    \node[vA,vHiRing,label={[vLbl]above:$u_1$}]         (u1) at (0.0,1.55) {};
    \node[vB,label={[vLbl]above:$u_2$}]         (u2) at (1.1,1.55) {};
    \node[vA,label={[vLbl]above:$u_3$}]         (u3) at (2.2,1.55) {};
    \node[vB,label={[vLbl]above:$u_4$}] (u4) at (3.3,1.55) {};
    \node[vB,label={[vLbl]below:$v_1$}]         (v1) at (0.0,0.15) {};
    \node[vA,label={[vLbl]below:$v_2$}]         (v2) at (1.1,0.15) {};
    \node[vB,label={[vLbl]below:$v_3$}]         (v3) at (2.2,0.15) {};
    \node[vA,label={[vLbl]below:$v_4$}]         (v4) at (3.3,0.15) {};
    \begin{scope}[on background layer]
      \draw[edgeN] (u2)--(u3)--(u4) (v1)--(v2)--(v3)--(v4);
      \draw[edgeN] (u2)--(v2) (u3)--(v3) (u4)--(v4);
      \draw[edgeK] (u1)--(u2) (u1)--(v1);
    \end{scope}
    \node at (1.65,-0.72) {(b) Ladder ($H_{\mathrm{lad}}$)};
  \end{scope}

  \begin{scope}[xshift=9.8cm,yshift=0cm]
    \node[vA,vHiRing,label={[vLbl]above:$a_1$}]         (a1) at (0.0,1.55) {};
    \node[vA,label={[vLbl]above:$a_2$}]         (a2) at (1.3,1.55) {};
    \node[vA,label={[vLbl]above:$a_3$}]         (a3) at (2.6,1.55) {};
    \node[vA,label={[vLbl]above:$a_4$}] (a4) at (3.9,1.55) {};
    \node[vB,label={[vLbl]below:$b_1$}] (b1) at (0.0,0.15) {};
    \node[vB,label={[vLbl]below:$b_2$}] (b2) at (1.3,0.15) {};
    \node[vB,label={[vLbl]below:$b_3$}] (b3) at (2.6,0.15) {};
    \node[vB,label={[vLbl]below:$b_4$}] (b4) at (3.9,0.15) {};
    \begin{scope}[on background layer]
      \draw[edgeN] (a2)--(b1) (a2)--(b2) (a2)--(b3) (a2)--(b4);
      \draw[edgeN] (a3)--(b1) (a3)--(b2) (a3)--(b3) (a3)--(b4);
      \draw[edgeN] (a4)--(b2) (a4)--(b3) (a4)--(b4);
      \draw[edgeK] (a1)--(b1) (a1)--(b2) (a1)--(b3);
    \end{scope}
    \node at (1.95,-0.72) {(c) $|i-j|\le2$ ($5$-site chain)};
  \end{scope}
\end{tikzpicture}
\caption{Bipartite permutation supercharge graphs $\Lambda$ for the three spin-chain families at $L=4$.
White and gray vertices mark the two bipartite parts $A$ and $B$.
In (a) each arrow $j\to j+1$ assigns the indicated factor $Z_{j+1}$ to $q_j$ in \eqref{eq:jw-majorana}.
In each panel the blue circle marks the first vertex of $A$, namely $1$ in (a), $u_1$ in (b), and $a_1$ in (c).
The corresponding edge operator reverses the signs of the terms on the blue edges.}
\label{fig:chains}
\end{figure}

\subsection{Open free-fermions-in-disguise chain}
\label{sec:ffd}

On the path $\Lambda=P_L$ ($L\ge2$), the odd vertices form $A$ and the even vertices form $B$ (\cref{fig:chains}(a)).
Ordering each part by increasing index gives a strong ordering since no two disjoint edges cross.

Choose the site order $1\prec\cdots\prec L$ and direct all edges to the right.
Each arrow $j\to j+1$ contributes $Z_{j+1}$ in \eqref{eq:jw-majorana}.
At $j=L$ we use $Z_{L+1}$ on an extra boundary spin, which commutes with every $\gamma_j$.
For real $c_j$ the $L$ generators and the two supercharges are
\begin{gather*}
  q_j=\gamma_j Z_{j+1}=\Biggl(\prod_{r=1}^{j-1}Z_r\Biggr)Y_j Z_{j+1}
  \qquad (1\le j\le L),\\*
  Q_A=\sum_{\substack{1\le j\le L\\ j\ \mathrm{odd}}}c_jq_j,
  \qquad
  Q_B=\sum_{\substack{1\le j\le L\\ j\ \mathrm{even}}}c_jq_j .
\end{gather*}
In \eqref{eq:hamiltonian} only neighboring pairs survive, and their common Jordan--Wigner string cancels.
Thus
\begin{align}
  h_j&=q_{j-1}q_j=(Y_{j-1}Z_{j-1})(Z_jY_j)Z_{j+1}=X_{j-1}X_jZ_{j+1}\qquad (2\le j\le L),\notag\\
  H_{\mathrm{FFD}}&=\tfrac12\{Q_A,Q_B\}=\sum_{j=2}^L b_j\,X_{j-1}X_jZ_{j+1},
  \qquad b_j=c_{j-1}c_j ,
  \label{eq:H-ffd}
\end{align}
which is the open chain~(1.2) of Ref.~\cite{sajat-FP-model}, related to Ref.~\cite{fendley-fermions-in-disguise} by exchanging $X$ and $Z$ on every site, in the supercharge form of Eq.~(4.6) there.
Every tuple of nonzero edge couplings $(b_2,\dots,b_L)$ arises from nonzero vertex couplings $(c_1,\dots,c_L)$.
The frustration graph is $G=L(P_L)^2=P_{L-1}^2$ (\cref{fig:fendley-graphs}), which is (even-hole, claw)-free.
At the first vertex, $\chi_1=Z_1$ changes the sign of $q_1$ alone and hence of the single bond $h_2$.
At the other end, $\chi_L=X_{L+1}$ changes the sign of $h_L$.
Here \cref{cor:spectrum} gives $d=\lfloor(L+1)/3\rfloor$ single-particle energies, and for generic couplings \cref{cor:modes,thm:factorization} give the corresponding modes and factorization.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.42cm,y=1cm,font=\small,
  row label/.style={anchor=east,align=right,inner sep=0pt}]
  \node[row label] at (-0.45,1.60) {Supercharge graph\\$\Lambda=P_7$};
  \node[row label] at (-0.45,0.00) {Frustration graph\\$G=P_6^2$};
  \foreach \j in {1,...,7} {
    \ifodd\j
      \node[vA,label={[vLbl]above:$q_\j$}] (q\j) at ({\j-1},1.60) {};
    \else
      \node[vB,label={[vLbl]above:$q_\j$}] (q\j) at ({\j-1},1.60) {};
    \fi
  }
  \foreach \j in {2,...,7}
    \node[vLbl] at ({\j-1.5},1.31) {$h_\j$};
  \node[eBlue,label={[vLbl]above:$h_2$}] (h2) at (0.5,0.35) {};
  \foreach \j in {4,6}
    \node[eNode,label={[vLbl]above:$h_\j$}] (h\j) at ({\j-1.5},0.35) {};
  \foreach \j in {3,5,7}
    \node[eNode,label={[vLbl]below:$h_\j$}] (h\j) at ({\j-1.5},-0.35) {};
  \begin{scope}[on background layer]
    \draw[edgeN] (q2)--(q3)--(q4)--(q5)--(q6)--(q7);
    \draw[edgeK] (q1)--(q2);
    \draw[edgeN] (h2)--(h3)--(h4)--(h5)--(h6)--(h7);
    \draw[edgeN] (h2)--(h4)--(h6) (h3)--(h5)--(h7);
  \end{scope}
\end{tikzpicture}
\caption{The two graphs of the open FFD chain.
Each bond $h_j=q_{j-1}q_j$ of the upper bipartite path lies above its vertex in the lower frustration graph $G=P_6^2$, as highlighted for the boundary bond $h_2$.}
\label{fig:fendley-graphs}
\end{figure}

\subsection{Square-ladder chain}
\label{sec:ladder}

The square ladder $P_2\square P_L$ ($L\ge2$) has top rail $u_1,\dots,u_L$, bottom rail $v_1,\dots,v_L$, and rungs $u_jv_j$ (\cref{fig:chains}(b)).
Ordering $A$ as $u_1,v_2,u_3,\dots$ and $B$ as $v_1,u_2,v_3,\dots$ gives the symmetric band $|i-j|\le1$ in \cref{fig:strong-ordering}(b).
We use one spin per rung, with the Jordan--Wigner string in rung order $1\prec\cdots\prec L$.
The commuting pair $q_{u_j},q_{v_j}$ shares the Majorana $\gamma_j$.

To make neighboring generators commute along each rail, attach $Z_{j+1}$ on the top rail and $Z_{j-1}$ on the bottom rail.
For the diagonal pair $u_j,v_{j+1}$ these factors reverse the Majorana sign twice, and for $v_j,u_{j+1}$ neither reverses it, so both pairs still anticommute.
On $L+2$ spins labeled $0,\dots,L+1$, up to the central factor $-Z_0$, the normalized supercharge operators of Eq.~(2.6) of Ref.~\cite{sajat-FP-model} are
\begin{equation}
  q_{u_j}=\gamma_jZ_{j+1},
  \qquad
  q_{v_j}=\gamma_jZ_{j-1}
  \qquad (1\le j\le L) .
  \label{eq:q-ladder}
\end{equation}
Thus $Q_A$ collects the terms at $u_j$ for odd $j$ and $v_j$ for even $j$, while $Q_B$ collects the remaining terms.
Summing separately over the rungs and the rails in \eqref{eq:hamiltonian}, we recover Eq.~(2.12) of Ref.~\cite{sajat-FP-model},
\begin{equation}
  \begin{aligned}
    H_{\mathrm{lad}} &= \sum_{j=1}^L c_{u_j}c_{v_j}\,Z_{j-1}Z_{j+1} \\
    &\quad + \sum_{j=2}^L \bigl(c_{u_{j-1}}c_{u_j}\,X_{j-1}X_jZ_{j+1}+c_{v_{j-1}}c_{v_j}\,Z_{j-2}Y_{j-1}Y_j\bigr) .
  \end{aligned}
  \label{eq:H-lad}
\end{equation}
Setting $c_{v_j}=0$ for all $j$ recovers \eqref{eq:H-ffd} with $c_j=c_{u_j}$.
For $c_{u_j}=c_{v_j}=1$ and fixed eigenvalues of $Z_0$ and $Z_{L+1}$, \eqref{eq:H-lad} reduces to the supersymmetric chain of Ref.~\cite{gyuri-susy-1} (unitarily equivalent to the Cooper-pair chain~\cite{cooper-anyon,gyuri-susy-2}).
For $L\ge3$, a rail edge and three rungs form a claw in the frustration graph $G$, whereas $L(\Lambda)^2$ coincides with the modified frustration graph of Ref.~\cite{sajat-FP-model} and $\mathcal{Q}^{(k)}$ matches its fixed-boundary charge~(3.12) term by term.

At the first vertex $u_1$ of $A$, we can take $\chi_{u_1}=X_0 Z_1$.
Indeed, $Z_1$ changes the signs of both $q_{u_1}$ and $q_{v_1}$, and $X_0$ changes the sign of $q_{v_1}$ alone.
Thus $\chi_{u_1}$ flips just the two terms highlighted in \cref{fig:chains}(b).
At the other end of the upper rail, the edge operator $\chi_{u_L}=X_{L+1}$ satisfies the relations~(5.2) of Ref.~\cite{sajat-FP-model} and flips the sign of $Z_{L+1}$.
For generic couplings on the full spin space, \cref{cor:modes,thm:factorization} give the $d=\lfloor(L+1)/2\rfloor$ ladder modes.

The four-rung ladder in \cref{fig:chains}(b) shows why \eqref{eq:cut-condition} uses both graphs.
Take $K=\delta(u_1)$ and $e=u_1u_2$.
In $G$, the rungs $u_2v_2$ and $u_3v_3$ belong to $N_G(e)\setminus K$ but are nonadjacent, since the generators on opposite sides of a square commute.
In $L(\Lambda)^2$, the two rungs are adjacent, but $e$ gains the opposite edge $v_1v_2$ as a neighbor.
This edge forms an induced matching with $u_3u_4$, another neighbor of $e$ outside $K$.
Thus $K$ satisfies \eqref{eq:cut-condition} but is a simplicial clique in neither graph.

\subsection{Symmetric band graphs and arbitrary-range spin chains}
\label{sec:five-site}

Symmetric band graphs realize $(2k+1)$-site spin chains of arbitrary interaction range.
For any integers $k,L\ge1$, let $\Lambda_{L,k}$ be the bipartite graph on $a_1,\dots,a_L$ and $b_1,\dots,b_L$ with $a_ib_j\in E$ precisely when $|i-j|\le k$.
These orderings form a strong ordering immediately: if $i<i'$, $j<j'$, $|i-j'|\le k$, and $|i'-j|\le k$, then both $i-j$ and $i'-j'$ lie strictly between $i-j'$ and $i'-j$, so $|i-j|\le k$ and $|i'-j'|\le k$.
To find the largest induced matching size $d$, note that the diagonal edges $a_ib_i$ at $i=1,1+(k+1),\dots$ give $d\ge\lfloor(L+k)/(k+1)\rfloor$.
Conversely, for any induced matching $\{a_{i_1}b_{j_1},\dots,a_{i_r}b_{j_r}\}$ ordered by \eqref{eq:monotone-matching}, the absence of edges $a_{i_s}b_{j_{s+1}}$ and $a_{i_{s+1}}b_{j_s}$ gives $j_{s+1}-i_s\ge k+1$ and $i_{s+1}-j_s\ge k+1$ (both differences are positive since $j_{s+1}>j_s\ge i_s-k$ and $i_{s+1}>i_s\ge j_s-k$).
Hence $i_s+j_s$ increases by at least $2(k+1)$ at each step across $[2,2L]$, giving $d=\lfloor(L+k)/(k+1)\rfloor$.

Again we order the spins by $1\prec\cdots\prec L$ and let $a_j$ and $b_j$ share the Majorana $\gamma_j$.
Taking $q_{b_j}=\gamma_j$ fixes the dressing of $\gamma_i$ in $q_{a_i}$.
For $j\ne i$ we must multiply $\gamma_i$ by $Z_j$ precisely when $a_ib_j$ is an edge, that is, when $1\le |i-j|\le k$.
Adding $k$ boundary spins at each end gives a uniform expression on the $L+2k$ spins labeled $1-k,\dots,L+k$,
\begin{equation}
  q_{a_j}=\gamma_j\prod_{1\le |r|\le k}Z_{j+r},
  \qquad
  q_{b_j}=\gamma_j
  \qquad (1\le j\le L) .
  \label{eq:q-five}
\end{equation}
The symmetry of the band ensures that $q_{a_i}$ contains an extra $Z_j$ exactly when $q_{a_j}$ contains an extra $Z_i$, so distinct generators in $A$ still anticommute.
Thus \eqref{eq:q-five} realizes $\Lambda_{L,k}$ as a $(2k+1)$-site spin chain with edge operators $\chi_{a_1}=X_{1-k}$ and $\chi_{a_L}=X_{L+k}$.
At $k=1$, this is the spatially reflected ladder \eqref{eq:H-lad} after a reparametrization of nonzero couplings.

At $k=2$ (\cref{fig:chains}(c)), setting $c_{a_j}=\alpha_j$ and $c_{b_j}=\beta_j$ yields the five-site Hamiltonian
\begin{align}
  H=\sum_{j=1}^L\alpha_j\Bigl(&\beta_{j-2}\,Y_{j-2}Y_jZ_{j+1}Z_{j+2}
    +\beta_{j-1}\,Z_{j-2}Y_{j-1}Y_jZ_{j+1}Z_{j+2}
    +\beta_j\,Z_{j-2}Z_{j-1}Z_{j+1}Z_{j+2} \nonumber\\*
  &+\beta_{j+1}\,Z_{j-2}Z_{j-1}X_jX_{j+1}Z_{j+2}
    +\beta_{j+2}\,Z_{j-2}Z_{j-1}X_jX_{j+2}\Bigr) ,
  \label{eq:H-five}
\end{align}
where $\beta_m=0$ for $m\notin\{1,\dots,L\}$.
For $L\ge4$, $h_{a_2b_4}=Z_0Z_1X_2X_4$ anticommutes with the three mutually commuting generators $h_{a_ib_i}$ ($i=1,2,4$), creating a claw in $G$ that places \eqref{eq:H-five} outside the line-graph and claw-free frameworks~\cite{chapman-jw,fermions-behind-the-disguise,unified-graph-th}; for $L\ge7$, $L(\Lambda)^2$ itself contains claws, such as $a_3b_5$ with $\{a_1b_1,a_4b_4,a_7b_7\}$.
Here $d=\lfloor(L+2)/3\rfloor$ and $\chi_{a_1}=X_{-1}$.
On the $L+4$ spins, \cref{cor:spectrum} yields all $2^d$ sign choices with multiplicity $2^{L+4-d}$.
Fixing the commuting boundary spins $Z_{-1},Z_0,Z_{L+1},Z_{L+2}$ gives an $L$-spin chain, while $\chi_{a_1}=X_{-1}$ exchanges the two sectors differing only in the sign of $Z_{-1}$, whose direct sum therefore realizes every sign choice with multiplicity $2^{L+1-d}$.

\subsection{General and spatially modulated bipartite permutation chains}
\label{sec:modulated}

For an asymmetric band such as $0\le j-i\le k$, the two sign changes within $A$ can occur separately.
Give $a_i$ and $b_j$ separate spins $A_i$ and $B_j$ and direct all edges from $A$ to $B$ in \eqref{eq:jw-majorana}.
This gives
\begin{equation}
  q_{a_i}=\gamma_{A_i}\prod_{j:\,a_ib_j\in E}Z_{B_j},
  \qquad
  q_{b_j}=\gamma_{B_j},
  \qquad
  \chi_{a_1}=Z_{A_1} .
  \label{eq:q-general}
\end{equation}
Each $q_v$ flips just the spin at $v$, so $Z_{A_1}$ anticommutes only with $q_{a_1}$.
Every nonempty ordered product of distinct generators, including $\chi_{a_1}$, either flips at least one spin or equals $Z_{A_1}$ and is therefore traceless.
Thus $\langle X\rangle_\infty=2^{-(p+q)}\operatorname{Tr}(X)$ on the full spin space.

Fix a strong ordering of a connected bipartite permutation graph with at least one edge.
For generic couplings, \cref{cor:modes,thm:factorization} apply for any site order.
For locality, interleave the rows using the neighbor intervals $[l_i,r_i]$ of \cref{sec:model}.
Read the $B$ row from left to right.
Just before each $B_j$, insert the spins $A_i$ with $l_i=j$ in increasing order of $i$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.26cm,y=1cm,font=\small,
  site/.style={minimum size=7.0mm},
  group/.style={draw=CadetBlue,line width=0.7pt}]
  \foreach \i/\x in {1/0,2/1.5,3/3,4/4.5,5/6.5,6/9.5}
    \node[vA,site] (a\i) at (\x,1.65) {$a_\i$};
  \foreach \j/\x in {1/1.5,2/4.5,3/6.5,4/8,5/9.5}
    \node[vB,site] (b\j) at (\x,0) {$b_\j$};
  \draw[edgeN] (a2)--(b2) (a3)--(b2) (a3)--(b3)
               (a4)--(b3) (a4)--(b4) (a5)--(b4) (a5)--(b5);
  \draw[edgeK] (a1)--(b1) (a2)--(b1) (a3)--(b1) (a4)--(b2) (a5)--(b3) (a6)--(b5);
  \foreach \j/\leftend/\rightend in {1/0/3,2/4/5,3/6/7,4/8/8,5/9/10} {
    \draw[group] (b\j.south)--({(\leftend+\rightend)/2},-0.81);
    \draw[group] (\leftend-0.32,-0.92) |- (\rightend+0.32,-0.81) -- (\rightend+0.32,-0.92);
  }
  \foreach \spin [count=\x from 0] in {A_1,A_2,A_3,B_1,A_4,B_2,A_5,B_3,B_4,A_6,B_5} {
    \node[font=\normalsize] at (\x,-1.25) {$\spin$};
    \ifnum\x>0 \node at (\x-0.5,-1.25) {$\prec$}; \fi
  }
\end{tikzpicture}
\caption{Site order for a modulated chain.
Each blue edge joins $a_i$ to its leftmost neighbor.
The bracket below $b_j$ lists the spins $A_i$ for which $a_ib_j$ is blue, followed by $B_j$.
Thus $A_1,A_2,A_3$ go just before $B_1$, while $B_4$ forms a group of its own.}
\label{fig:site-order}
\end{figure}

The neighbor intervals in \cref{fig:site-order} are $[1,1]$, $[1,2]$, $[1,3]$, $[2,4]$, $[3,5]$ and $[5,5]$.
For example, $a_4$ has neighbors $b_2,b_3,b_4$, so $A_4$ goes immediately before $B_2$.
The first vertices of the two parts give $\chi_{a_1}=Z_{A_1}$ and $\chi_{b_1}=Z_{B_1}$, even though $B_1$ is fourth in the spin order.

To compute $h_{a_4b_3}$, write $S=Z_{A_1}Z_{A_2}Z_{A_3}Z_{B_1}$ for the string to the left of $A_4$.
Then
\begin{align*}
  q_{a_4}&=\gamma_{A_4}Z_{B_2}Z_{B_3}Z_{B_4}=S\,Y_{A_4}Z_{B_2}Z_{B_3}Z_{B_4},\\
  q_{b_3}&=\gamma_{B_3}=S\,Z_{A_4}Z_{B_2}Z_{A_5}Y_{B_3}.
\end{align*}
The common string $S$ and the two factors of $Z_{B_2}$ cancel, leaving $h_{a_4b_3}=X_{A_4}Z_{A_5}X_{B_3}Z_{B_4}$.

In general the strings to the left of $A_i$ cancel, so $h_{a_ib_j}$ acts within the interval from $A_i$ to $B_{r_i}$.
Its $B$ sites are precisely the neighbors of $a_i$.
For each $A_h$ in it, the insertion rule gives $l_h\le r_i$.
Monotonicity of the left endpoints gives $h\ge i$, and that of the right endpoints gives $r_h\ge r_i$.
Thus every such $a_h$ is adjacent to $b_{r_i}$.
The interval contains at most $\Delta$ sites of each part, hence at most $2\Delta$ sites in total.

\section{Outlook}
\label{sec:outlook}

We used a strong ordering of the supercharge graph to prove that the charges commute, to construct an edge operator, and to derive the inversion relation.
It would be interesting to determine how far the free-fermion solution extends beyond bipartite permutation graphs.
Among bipartite graphs, the permutation graphs are precisely those without asteroidal triples~\cite{hell-huang}.
This characterization suggests studying triangle-free graphs without asteroidal triples, even when they are not bipartite.
We can still define $H=\frac12(Q^2-\sum_v c_v^2)$ with $Q=\sum_v c_vq_v$ by requiring distinct $q_v$ to commute on edges and anticommute otherwise.

Even on a bipartite graph, we may need to flip more than one sign to construct an edge operator.
For example, on a three-rung ladder with a leaf attached to each corner, no vertex satisfies the criterion in \cref{prop:boundary}.
Let $\ell_1$ and $\ell_2$ be the two leaves at the left end.
The two edges connecting them to the ladder form a cut satisfying \eqref{eq:cut-condition}, so $Z_{\ell_1}Z_{\ell_2}$ satisfies the boundary identity \eqref{eq:boundary}.
On the eight-cycle $C_8$, the inversion relation holds even though no nonempty cut satisfies \eqref{eq:cut-condition}.
Such examples call for a more general rule for choosing the initial Krylov operator from the graph and the vertex couplings.

In the open chains of \cref{sec:chains}, either end provides a natural starting point for the Krylov construction.
Under periodic boundary conditions, the charges of the FFD chain still commute, but the degeneracies of the open chain split~\cite{fendley-fermions-in-disguise}.
The transfer matrices of the periodic FFD and multi-spin chains satisfy coupled functional relations~\cite{zheng-hffd-exact,fukai-periodic-notes}.
For the band graphs $\Lambda_{L,k}$ of \cref{sec:five-site}, we can impose periodic boundary conditions by replacing $|i-j|$ with the distance between $i$ and $j$ around a ring.
It remains to determine whether analogous functional relations hold for arbitrary $k$.

The Krylov approach may provide a common description of our supercharge models and other free-fermion models whose frustration graphs contain claws~\cite{sajat-claws,pozsgay-ffd-without-degeneracies,ruh2026krylov}.
To see the connection, we add a vertex for $\chi_v$ to the frustration graph $G$ and join it to each vertex whose generator $h_e$ anticommutes with $\chi_v$.
Conjecture~2 of Ref.~\cite{ruh2026krylov} predicts that, after cancellations, each Krylov operator $\phi_j$ in \eqref{eq:krylov-basis} can be written as a linear combination of products along induced paths starting at $\chi_v$.

\section*{Acknowledgments}

The author was supported by JSPS KAKENHI Grant-in-Aid for Early-Career Scientists (Grant No.~JP26K17045), JSPS KAKENHI Grant-in-Aid for JSPS Fellows (Grant No.~JP26KJ0404), and the JSPS Bilateral Program with MTA (Project No.~120263802).

\section*{Use of AI}

The author asked which graphs give rise to supercharge Hamiltonians with an exact free-fermion solution and identified connected bipartite permutation graphs as one such class.
AI models, including Astra~6.3 (OpenAI) and Claude Opus~5.5 (Anthropic), developed and wrote the proofs, performed numerical checks on small graphs, and drafted the entire manuscript.
The author reviewed the manuscript, checked the proofs and numerical calculations, and takes full responsibility for the content of the paper.

\appendix
\crefalias{section}{appendix}

\section{Proof of mutual commutativity}
\label{app:commuting}

\begin{proof}[Proof of \cref{thm:mutual}]
We prove \eqref{eq:mutual-commuting} for every subdivided-claw-free bipartite graph $\Lambda=(A\sqcup B,E)$ (establishing both \cref{thm:mutual} and the sufficiency in \cref{prop:bipartite-iff}).
By \cref{cor:commuting} (and the endpoint-exchange argument in the proof of \cref{prop:bipartite-iff}), $[H,\mathcal{Q}^{(k)}]=0$ identically in the vertex couplings for all $k\ge0$, and setting couplings to zero preserves these identities on every induced subgraph.
We induct on the number of vertices; since $T(u)$ factors over connected components into commuting factors, we may take $\Lambda$ connected.

Two induced matchings $M_1,M_2$ with endpoint sets $U_1,U_2$ multiply to
\begin{equation}
  \Biggl(\prod_{e\in M_1}b_eh_e\Biggr)
  \Biggl(\prod_{f\in M_2}b_fh_f\Biggr)
  =\pm c_D^2c_Sq_S ,
  \label{eq:expansion}
\end{equation}
where $D=U_1\cap U_2$, $S=U_1\mathbin{\triangle}U_2$, $c_X=\prod_{x\in X}c_x$, and $q_S$ is the product of $q_s$ ($s\in S$) in a fixed order.
Thus
\begin{equation}
  [\mathcal{Q}^{(j)},\mathcal{Q}^{(k)}]=\sum_{(D,S)}y_{D,S}\,c_D^2c_S\,q_S ,
  \label{eq:commutator-expansion}
\end{equation}
with integers $y_{D,S}$ depending only on $j,k$ and the subgraph induced on $D\cup S$.
If $D\cup S\subsetneq A\sqcup B$, setting $c_w=0$ for $w\notin D\cup S$ restricts to that smaller induced subgraph without changing $y_{D,S}$, so $y_{D,S}=0$ by induction.
Every nonzero term in \eqref{eq:commutator-expansion} therefore has full support $D\cup S=A\sqcup B$.

Suppose toward a contradiction that some $y_{D,S}\neq0$, and pick a contributing pair $M_1,M_2$ whose products $h_{M_1}$ and $h_{M_2}$ anticommute, so $U_1\cup U_2=A\sqcup B$.
A common edge $ab\in M_1\cap M_2$ would have no neighbor outside $\{a,b\}$ in $U_1\cup U_2=A\sqcup B$, forming a separate component on which $M_1=M_2=\{ab\}$ commute, contradicting connectivity and anticommutation; hence $M_1\cap M_2=\emptyset$.
Each $x\in D$ therefore has exactly two neighbors in $A\sqcup B$, namely its distinct partners $s_1$ in $M_1$ and $s_2$ in $M_2$.
Neither partner lies in $D$: if $s_1\in D\subseteq U_2$, then $s_1$ would be a neighbor of $x$ in $U_2$, forcing $s_1=s_2$ and a common edge.
Thus $D$ is an independent set, and every edge of $M_1$ either joins $D$ to $S$ or lies inside $S$ with neither endpoint adjacent to $D$.
Because $h_{M_1}$ and $h_{M_2}$ square to $1$, anticommute, and multiply to $\pm q_S$, we have $\{h_{M_1},q_S\}=0$, so some edge $e\in M_1$ satisfies $\{h_e,q_S\}=0$.

Conservation and the Jacobi identity yield $[H,[\mathcal{Q}^{(j)},\mathcal{Q}^{(k)}]]=0$.
Expanding via \eqref{eq:commutator-expansion}, $(e,D,S)$ contributes $2y_{D,S}h_eq_S$ to the coefficient of $b_ec_D^2c_S$.
Suppose another triple $(e',D',S')$ with $D'\sqcup S'=A\sqcup B$ gives the same coupling monomial,
\begin{equation}
  b_{e'}c_{D'}^2c_{S'}=b_ec_D^2c_S .
  \label{eq:monomial-match}
\end{equation}
Every cubed vertex in \eqref{eq:monomial-match} is an endpoint of $e'$, and both endpoints of $e'$ have exponent at least $2$.
If $e=xs$ with $x\in D$ and $s\in S$, then $x$ is the unique cubed vertex and the squared vertices are $\{s\}\cup(D\setminus\{x\})$; independence of $D$ forces $e'=e$.
If $e=s_1s_2$ with $s_1,s_2\in S$, there is no cubed vertex and the squared vertices are $D\cup\{s_1,s_2\}$; since $D$ is independent and nonadjacent to $s_1,s_2$, the only edge inside $D\cup\{s_1,s_2\}$ is $e$, again forcing $e'=e$.
Cancelling $b_e$ from \eqref{eq:monomial-match} gives $(D',S')=(D,S)$, so no other term can cancel $(e,D,S)$, forcing $2y_{D,S}=0$, a contradiction.
\end{proof}

\begin{lem}[Edge-generator characterization of the subdivided claw]
\label{lem:claw}
A bipartite graph $\Lambda$ contains an induced subdivided claw if and only if some edge $e$ and induced matching $\{f_1,f_2,f_3\}$ satisfy $\{h_e,h_{f_i}\}=0$ for $i=1,2,3$.
\end{lem}

\begin{proof}
On the subdivided claw in \cref{fig:claw}(a), take the outer edges as the matching and any inner edge as $e$.
Conversely, write $e=ab$.
Each $f_i$ disjoint from $e$ has exactly one endpoint adjacent to $a$ or $b$.
If all three $f_i$ are disjoint from $e$, at least two, say $f_1$ and $f_2$, have an endpoint adjacent to the same vertex, say $a$; then $a$, $f_1$, $f_2$, and either $f_3$ (if $f_3$ has a neighbor of $a$) or the path $a\,b\,x$ (if $x\in f_3$ is adjacent to $b$) induce a subdivided claw centered at $a$.
If $f_1$ contains $a$, then $f_2$ and $f_3$ contain neither $a$ nor a neighbor of $a$, so both are disjoint from $e$ and each has a neighbor of $b$; together with $b\,a\,y$ (where $f_1=ay$), they induce a subdivided claw centered at $b$.
Absence of extra edges follows from bipartiteness and $\{f_1,f_2,f_3\}\in\mathcal{M}_3(\Lambda)$.
\end{proof}

\section{Boundary identities and inversion relation}
\label{app:inversion}

We first prove the criterion for an arbitrary finite simple bipartite graph.
We use the strong ordering only to select the first vertex and to prove inversion.

\begin{proof}[Proof of \cref{prop:boundary}]
Suppose that $v$ occupies either marked position in \cref{fig:forbidden-vertices}.
Set $c_x=1$ on the displayed vertices and $c_x=0$ elsewhere.
The outer edges $f,g$ form the unique two-edge induced matching in the drawing, so
\begin{equation*}
  T_\Lambda(u)=1-uH+u^2h_fh_g .
\end{equation*}
Every displayed edge at $v$ has a generator that anticommutes with both $h_f$ and $h_g$.
This violates \eqref{eq:cut-condition} for $K=\delta(v)$ and implies that $H_v$ commutes with $h_fh_g$.
Thus the coefficient of $u^3$ in \eqref{eq:boundary} is zero on the left and $2H_vh_fh_g\chi_v$ on the right.
The latter is nonzero since $H_v^2$ is $2$ in (a) and $1$ in (b).

Conversely, suppose neither configuration occurs.
We show that for each $e=vw$ at most one edge of any induced matching $M$ in $\Lambda-v$ has a generator anticommuting with $h_e$.
Suppose there were two such edges $f,g$.
If both have an endpoint adjacent to $v$, they give (a).
If neither does, both edges avoid $w$ since $w$ is adjacent to $v$.
Each must then have an endpoint adjacent to $w$, giving (b).
In the remaining case write $f=xy$ and $g=zt$ with $vx,wz\in E$ and neither endpoint of $g$ adjacent to $v$.
Since $vw\in E$, we have $w\notin g$.
The induced matching condition gives $w\notin f$ and $xz\notin E$.
Also $wy\notin E$, since otherwise $e,f$ would be opposite sides of a 4-cycle and their generators would commute.
Bipartiteness excludes all remaining chords, so $y,x,v,w,z$ induce a path as in (a), a contradiction.
This proves the equivalence with \eqref{eq:cut-condition} for nonempty stars.

Write $X=T_{\Lambda-v}(u)$ and $N[x]=N(x)\cup\{x\}$.
Separating out the matchings that use an edge at $v$ gives
\begin{equation}
  T_\Lambda(u)=X-u\sum_{w\in N(v)}b_{vw}h_{vw}T_{\Lambda-N[v]-N[w]}(u) .
  \label{eq:first-edge}
\end{equation}
We claim that
\begin{equation}
  \frac12\{H_v,X\}=\sum_{w\in N(v)}b_{vw}h_{vw}T_{\Lambda-N[v]-N[w]}(u) .
  \label{eq:star-anticomm}
\end{equation}
In the anticommutator, pair an edge $e=vw$ from $H_v$ with an induced matching $M$ from $X$.
If $h_e$ anticommutes with one factor of $h_M$, it anticommutes with exactly one by the preceding argument, and the term vanishes.
Otherwise every edge of $M$ either forms an induced matching with $e$ or is opposite $e$ on a 4-cycle.
At most one edge $f$ can be opposite $e$, since two such edges would give (a).
If such an $f$ exists, all remaining edges of $M$ are disjoint from the square and have no edges to it.
Replacing $e,f$ by the other two sides of the square, taking the side at $v$ from $H_v$, therefore gives another such pair.
This operation is an involution, and the two terms cancel by \eqref{eq:four-cycle}.
What remains is precisely the sum over pairs for which $M\cup\{e\}$ is an induced matching, proving \eqref{eq:star-anticomm} and hence \eqref{eq:recursion}.

Finally, $Y=T_\Lambda(u)-X=-\tfrac u2\{H_v,X\}$ commutes with $H_v$ since $[H_v,Y]=-\tfrac u2[H_v^2,X]=0$.
As $\chi_v$ commutes with $X$ and anticommutes with $Y$, we obtain
\begin{equation*}
  [\chi_v,T_\Lambda(u)]=-2Y\chi_v
  =u\{H_v,X\}\chi_v
  =\frac u2\bigl\{[H,\chi_v],T_\Lambda(u)\bigr\} ,
\end{equation*}
where the last equality uses \eqref{eq:Hv}.
For an isolated vertex $H_v=Y=0$ and both identities hold trivially.
\end{proof}

The same proof gives the boundary identity for any cut $K=\delta(S)$ satisfying \eqref{eq:cut-condition}.
Write $H_K=\sum_{e\in K}b_eh_e$ and let $X$ be the sum of the terms of $T_\Lambda(u)$ whose matchings avoid $K$.
Since $K$ is a clique in $G$, $H_K^2$ is scalar and each induced matching meets $K$ at most once.
Thus $\chi_S$ commutes with $X$ and anticommutes with $Y=T_\Lambda(u)-X$.
Since $[H,\chi_S]=2H_K\chi_S$, it suffices as above to prove $Y=-\tfrac u2\{H_K,X\}$.

In this anticommutator, pair $e\in K$ with an induced matching $M$ avoiding $K$.
By the second condition in \eqref{eq:cut-condition}, at most one factor of $h_M$ anticommutes with $h_e$.
If there is one, the term vanishes.
The pairs for which $M\cup\{e\}$ is an induced matching give exactly $Y$ after multiplication by $-u/2$.
In every remaining pair, some $f\in M$ is opposite $e$ on a 4-cycle.
Exactly one of the other two sides, say $e'$, belongs to $K$, since a cut meets a cycle an even number of times.
If another $g\in M$ were opposite $e$ on a second 4-cycle, then $e'$ would share a vertex with $f$ and be joined to $g$ by exactly one edge, since $f,g$ form an induced matching.
Thus $f,g\in N_G(e')\setminus K$, contradicting \eqref{eq:cut-condition}.
All other edges of $M$ therefore avoid the square and its neighbors.
Exchanging $e,f$ for the other two sides, with $e'$ taken from $H_K$, pairs the contributions with opposite signs by \eqref{eq:four-cycle}.

\begin{lem}[First vertex of a strong ordering]
\label{lem:strong}
The first vertex $v=a_1$ of $A$ in a strong ordering avoids both configurations in \cref{fig:forbidden-vertices}.
\end{lem}

\begin{proof}
Suppose one of the configurations occurs.
Its outer edges form an induced matching in $\Lambda-v$, so we can write them as $a_ib_j$ and $a_{i'}b_{j'}$ with $1<i<i'$ and $j<j'$ by \eqref{eq:monotone-matching}.
In (a), $vb_{j'}$ crosses $a_ib_j$, forcing $a_ib_{j'}$ by \eqref{eq:strong}.
In (b), the center $w\in B$ is adjacent to $v,a_i,a_{i'}$.
We must have $b_j<w$, since otherwise $a_{i'}w$ and $a_ib_j$ would force $a_{i'}b_j$.
But then $vw$ crosses $a_ib_j$, forcing $vb_j$.
In either case the extra edge contradicts inducedness.
\end{proof}

\begin{proof}[Proof of \cref{thm:inversion}]
Suppose that $\Lambda$ is a counterexample with the fewest vertices.
Since $T_\Lambda(u)$ and $P_\Lambda(u^2)$ factor over connected components, and \eqref{eq:inversion} holds on a single vertex and on a single edge, $\Lambda$ is connected with at least three vertices.
We have $a_1b_1\in E$.
Otherwise a neighbor $b_j$ of $a_1$ and a neighbor $a_i$ of $b_1$ give crossing edges $a_1b_j$ and $a_ib_1$, forcing $a_1b_1\in E$ by \eqref{eq:strong}.

As in \eqref{eq:expansion}, write
\begin{equation}
  T_\Lambda(u)T_\Lambda(-u)-P_\Lambda(u^2)=\sum_{(D,S)}y_{D,S}(u)\,c_D^2c_S\,q_S ,
  \label{eq:inversion-expansion}
\end{equation}
where the pairs $M_1\ne M_2$ of induced matchings with endpoint sets $U_1,U_2$ contribute to $D=U_1\cap U_2$ and $S=U_1\mathbin{\triangle}U_2$, and the pairs $M_1=M_2$ cancel against $P_\Lambda(u^2)$.
Setting couplings to zero restricts \eqref{eq:inversion-expansion} to induced subgraphs, on which \eqref{eq:inversion} holds, so $y_{D,S}\ne0$ requires $D\cup S=A\sqcup B$.

Let $v=a_1$.
By \eqref{eq:recursion}, the part of $T_\Lambda(u)T_\Lambda(-u)$ odd in $q_v$ is
\begin{equation}
  \frac u2\Bigl(T_{\Lambda-v}(u)\{H_v,T_{\Lambda-v}(-u)\}-\{H_v,T_{\Lambda-v}(u)\}T_{\Lambda-v}(-u)\Bigr)
  =\frac u2\bigl[T_{\Lambda-v}(u)T_{\Lambda-v}(-u),H_v\bigr]=0 ,
  \label{eq:odd-part}
\end{equation}
because $T_{\Lambda-v}(u)T_{\Lambda-v}(-u)$ is scalar.
Hence $y_{D,S}\ne0$ requires $a_1\in D$, and by symmetry $b_1\in D$.
Take such a pair $(D,S)$ and matchings $M_1\ne M_2$ contributing to it.
Both $U_1$ and $U_2$ contain the adjacent vertices $a_1$ and $b_1$, so the induced matchings $M_1$ and $M_2$ both contain the edge $a_1b_1$.
Every other vertex lies in $U_1$ or $U_2$ and is therefore adjacent to neither $a_1$ nor $b_1$, so $\{a_1,b_1\}$ is a connected component of $\Lambda$, a contradiction.
\end{proof}

\section{Generic couplings and polynomial roots}
\label{app:generic}

Let $\Lambda=(A\sqcup B,E)$ be a connected bipartite permutation graph with at least one edge and let $v$ satisfy the criterion in \cref{prop:boundary}.
Set $y_w=c_w^2$.
Both $P_\Lambda$ and $P_{\Lambda-v}$ have degree at most $1$ in each variable $y_w$.

To see that $P_\Lambda$ is irreducible as a polynomial in $x$ and the $y_w$, write $P_\Lambda=gh$ with $g=h=1$ at $x=0$.
No variable $y_w$ can appear in both $g$ and $h$.
The coefficient of $x$ in $P_\Lambda$ is $-\sum_{ab\in E}y_ay_b$, which equals the sum of the coefficients of $x$ in $g$ and $h$, so adjacent vertices must belong to the same factor.
By connectedness, one factor contains no $y_w$, and setting all $y_w=0$ shows that it equals $1$.

Because $\Lambda$ is connected with at least one edge, $v$ has at least one incident edge, so $P_\Lambda$ contains $y_v$ whereas $P_{\Lambda-v}$ does not.
Thus $P_\Lambda$ does not divide $P_{\Lambda-v}$, the two polynomials are coprime, and their resultant with respect to $x$ is a nonzero polynomial in the $y_w$.

\begin{proof}[Proof of \cref{prop:roots}]
Because only equal basis monomials contribute to the identity coefficient $\langle\cdot\rangle_\infty$, this functional is cyclic, so \eqref{eq:Phi-chi-anticomm} gives
\begin{equation}
  \langle\chi_v\,\Phi_\Lambda(u)\rangle_\infty
  =\tfrac12\bigl\langle\{\Phi_\Lambda(u),\chi_v\}\bigr\rangle_\infty
  =\frac{P_{\Lambda-v}(u^2)}{P_\Lambda(u^2)} .
  \label{eq:edge-coefficient}
\end{equation}
For generic couplings $\deg P_\Lambda=d$ and $\gcd(P_\Lambda,P_{\Lambda-v})=1$, so every zero of $P_\Lambda(u^2)$ is a pole of $\Phi_\Lambda(u)$.

For real couplings, $\operatorname{ad}_H$ is self-adjoint for the inner product $(X,Y)=\langle X^\dagger Y\rangle_\infty$ with $\|X\|^2=(X,X)$.
Decomposing $\chi_v=\sum_\lambda X_\lambda$ into orthogonal eigencomponents $[H,X_\lambda]=\lambda X_\lambda$ gives $\phi_j=\sum_\lambda(\lambda/2)^jX_\lambda$ and hence $\Phi_\Lambda(u)=\sum_\lambda X_\lambda/(1-u\lambda/2)$ from \eqref{eq:krylov-basis} and \eqref{eq:krylov}.
Taking the inner product with $\chi_v$ and averaging \eqref{eq:edge-coefficient} over $u$ and $-u$ yields the Stieltjes representation
\begin{equation}
  \frac{P_{\Lambda-v}(x)}{P_\Lambda(x)}
  =\sum_\lambda\frac{\|X_\lambda\|^2}{1-x\lambda^2/4},
  \qquad x=u^2 .
  \label{eq:stieltjes}
\end{equation}
Every pole on the right-hand side is simple and positive with negative residue, establishing \eqref{eq:root-sign} and the first two assertions of \cref{prop:roots}.
By continuity, every finite root of $P_\Lambda$ remains real for arbitrary real couplings, and $P_\Lambda(x)\ge1$ for $x\le0$ forces every finite root to be positive.
\end{proof}

For the trees covered by \cref{prop:roots}, $L(\Lambda)^2$ coincides with the frustration graph and is claw-free, where real-rootedness is known for unit weights~\cite{chudnovsky-seymour} and positive weights~\cite{engstrom-weighted-clawfree,leake-ryder-multivariate-independence}.
For general bipartite permutation graphs, $L(\Lambda)^2$ can contain claws, as in the six-rung square ladder, with weights $b_{ab}^2=c_a^2c_b^2$.

\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}